\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,footskip=26pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,enumitem,xcolor,tikz,caption}
\usetikzlibrary{arrows.meta}
\definecolor{navy}{RGB}{26,56,88}
\definecolor{teal}{RGB}{0,103,101}
\usepackage[colorlinks,linkcolor=navy,citecolor=teal,urlcolor=navy,
 pdftitle={Optimal Online Load Balancing on Unrelated Machines with i.i.d. Arrivals}]{hyperref}
\usepackage{bookmark}
\setlist{leftmargin=*,topsep=.4em,itemsep=.25em,parsep=0pt}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}%
}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{claim}[theorem]{Claim}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{plain}
\newcommand{\E}{\mathbb{E}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\ALG}{\mathrm{ALG}}
\newcommand{\Poi}{\mathrm{Poi}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\tO}{\widetilde O}
\newcommand{\ee}{\mathrm e}
\newcommand{\SSS}{\mathcal S}
\newcommand{\RR}{\mathcal R}
\newcounter{algorithm}
\newenvironment{algorithm}[1]{%
  \begin{center}\begin{minipage}{.97\linewidth}%
  \refstepcounter{algorithm}%
  \hrule\smallskip
  \noindent\textbf{Algorithm \thealgorithm. #1}\par
  \smallskip\hrule\smallskip
}{%
  \par\smallskip\hrule
  \end{minipage}\end{center}%
}

\title{\Large\bfseries Optimal Online Load Balancing \\on Unrelated Machines with i.i.d. Arrivals}
\author{%
  Xin Cheng\thanks{Shanghai University of Finance and Economics.
    \texttt{2024214437@stu.sufe.edu.cn}}%
  \and
  Jianhao Jia\thanks{The University of Hong Kong.
    \texttt{jianhao@hku.hk}}%
  \and
  Bo Peng\thanks{Tel Aviv University.
    \texttt{ahqspbo@gmail.com}}%
}
\date{}

\begin{document}
\maketitle
\vspace{-2.3em}

\begin{abstract}
We give a deterministic online algorithm for scheduling i.i.d.\ jobs
on $m$ unrelated machines. Given the horizon and a finite distribution
over processing-time vectors, the algorithm runs in almost linear time
and achieves an expected makespan within a factor of $O(\log\log m)$
of the expected offline optimum. This ratio is optimal up to constant
factors even for randomized algorithms.
\end{abstract}

\section{Introduction}\label{sec:intro}

In online load balancing, each arriving job reveals its processing time
on each of $m$ machines and must be assigned immediately and irrevocably
to one machine. Our goal is to minimize the \emph{makespan}, the maximum
total load on any machine. Under adversarial arrivals, the optimal
competitive ratio is $\Theta(\log m)$~\cite{aspnes,anr}, even for
randomized algorithms and unit jobs with only two eligible machines.

Stochastic arrivals enable an exponential improvement. In the classical
\emph{Power of Two Choices}~\cite{abku}, when each unit job samples two
machines independently and uniformly, greedy achieves the optimal
$O(\log\log m)$ ratio. In \emph{graph balancing}, each job is a uniform
edge of a known base graph, and even mild irregularity can degrade
greedy sharply; Bansal, Prabhu, Singla, and Sundaram~\cite{bpss}
obtained the optimal $O(\log\log m)$ ratio for every base graph by
decomposing the graph and reserving greedy comparisons for overflow.

On unrelated machines, a job can have any number of eligible machines
and an arbitrary processing time on each. Without knowledge of the
distribution, even i.i.d.\ arrivals cannot beat
$\Omega(\sqrt{\log m})$~\cite{wang}. Bansal et
al.~\cite{bpss} asked whether a
$\mathrm{poly}(\log\log m)$ competitive ratio is possible for unrelated
machines when the distribution of processing-time vectors is known.
We answer this question affirmatively for i.i.d.\ draws, extending the
optimal $O(\log\log m)$ guarantee to every finite distribution over
processing-time vectors with a deterministic online algorithm.

\subsection{Model and Main Result}\label{sec:model}

The algorithm knows the number of machines $m\ge1$ (indexed by
$[m]:=\{1,\ldots,m\}$), the horizon $T\ge1$, and an explicitly given
finite distribution over processing-time vectors
$p=(p_1,\ldots,p_m)\in[0,\infty]^m$. We call each vector in the support
a \emph{job type}; the input table lists each type's probability and
finite (\emph{eligible}) entries. Each type has at least one finite
entry, and we discard rows of probability zero.

The $T$ jobs $p_1,\ldots,p_T$ (with $p_t=(p_{t1},\ldots,p_{tm})$)
are drawn independently from this distribution. On seeing $p_t$, the
algorithm immediately and irrevocably assigns job $t$ to some eligible
machine $i$ ($p_{ti}<\infty$), adding $p_{ti}$ to its load. Let $\ALG_T$
denote the resulting online makespan and $\OPT_T$ the offline optimum,
\[
 \OPT_T=\min_{f:[T]\to[m]}\max_{i\in[m]}\sum_{t:\,f(t)=i} p_{ti}.
\]
Throughout, $\log$ denotes the natural logarithm, and all tie-breaking
orders are fixed deterministically in advance. Let $N$ denote the
combined sparse size of the distribution table and the arriving jobs.

\begin{theorem}\label{thm:main}
There is a deterministic online algorithm such that, for every
horizon $T\ge1$ and every explicitly given finite distribution,
\[
 \E[\ALG_T]\le C\log\log(m+\ee^\ee)\,\E[\OPT_T]
\]
for an absolute constant $C$.
\end{theorem}

While the makespan guarantee assumes i.i.d.\ draws from the given
distribution, the algorithm runs in $N^{1+o(1)}$ worst-case total time
on every sequence of jobs with at least one eligible machine each: any
arriving job outside the support is sent directly to a fastest machine
without updating the internal state. To avoid interrupting the flow of
the competitive-ratio analysis, we defer the implementation and
running-time analysis to Appendix~\ref{app:time}.

The dependence on $m$ is tight, even for randomized algorithms. Take
$T=m$ unit jobs, each with two machines sampled independently and
uniformly with replacement. Azar et al.~\cite{abku} show that every online algorithm has expected
makespan $\Omega(\log\log m)$ on this distribution, whereas the offline
optimum is constant except with probability $O(1/m)$. Since
$\OPT_m\le m$ always, $\E[\OPT_m]=O(1)$.

For i.i.d.\ arrivals from an unknown distribution, when only $m$ and $T$
are given, the optimal competitive ratio over all horizons is
$\Theta(\sqrt{\log m})$. The random-order results of Cheng et
al.~\cite{cfpt} and Wang, Xu, and Zhang~\cite{wxz} each imply the
$O(\sqrt{\log m})$ upper bound in this model, since the arrival order is
uniform conditional on the multiset of jobs. Yuanhongde
Wang~\cite{wang} proves the matching lower bound even for graph
balancing.

\subsection{High-Level Overview}\label{sec:overview}

Suppose we have a collection of jobs that admit a schedule of constant
makespan on $q$ machines. The exponential-weight algorithm of Aspnes
et al.~\cite{aspnes} then gives a makespan of $O(\log(q+1))$. If we
could partition the instance online into groups of
$\mathrm{poly}(\log m)$ machines, retaining a constant-load schedule
in each group, we would get the desired $O(\log\log m)$ bound. Which
choices should we keep as we build the groups?

Consider the following deterministic example. Each of $n$ unit jobs can
run on either of two common machines $i_1,i_2$ or on its own machine
$z_r$. The offline optimum is~$1$. Comparing all three choices connects
all $n+2$ machines, whereas keeping only $\{i_1,i_2\}$ raises the
optimum to $\lceil n/2\rceil$. In fact, if we keep exactly two choices per job
and the resulting instance admits makespan $D$, at least $n-2D$ jobs
retain their private machine. One of $i_1,i_2$ must therefore be
connected to at least $(n-2D)/2$ private machines.

Yet greedy on the star with pairs $\{i_1,z_r\}$ achieves makespan
one in every order, since each job brings an unused leaf. Applying
the $O(\log(q+1))$ bound to the whole star misses this simple
structure. We exploit it whenever a job joins two groups.

\paragraph{Adaptive comparisons.}
Work at a scale where eligible costs are at most one and the expected
offline optimum is $O(1)$. Section~\ref{sec:scaling} removes the need to know
the scale by restarting on fresh suffixes. For the analysis we let the number of draws follow a Poisson distribution, which makes the type counts independent.

As in Threshold-Greedy~\cite{bpss}, jobs first follow default routes
of bounded expected load. A frequent type may need several default
machines. We represent its route by a virtual vertex, its \emph{anchor},
and measure private work there so that bounding the anchor loads
bounds the physical load from these routes (Section~\ref{sec:defaults}).

After accumulating $\Theta(\log\log m)$ private work, an anchor
starts comparing alternatives from an ordered backup list for
each type. In the simplest case we compare the anchor with the
first listed machine outside its group and join their groups.
At each level these pairs form a forest, so assigning each edge
to its child gives load at most one. If the list lies entirely
inside the group, we compare the anchor and all listed machines.
These \emph{internal} jobs retain their full menus, which we must
now design to keep the offline load small.

\paragraph{Congestion and promotion.}
Listing a machine more often helps schedule internal jobs but lets
more anchors join the same group. We cap the expected work offered
to a machine at $\ee^{y_j}$ on level $j$, where $y_0=\Theta(\log\log m)$
and $y_{j+1}=2y_j$. When a group becomes congested, its anchors can
advance to a level with a larger cap. This is affordable because a
given anchor reaches level $j$ with probability at most $\ee^{-8y_j}$
apart from a common exceptional event.

We choose the option of minimum weighted cost and increase its
weight multiplicatively with the assigned load. A group closes when
its weight increments exhaust the initial weights of its participants.
A dual argument then certifies overload on the menus used. Since the
merging jobs fit at unit load, the cause must be the internal jobs
or repeated conflicts of the kind described in Section~\ref{sec:dispatch}.

Bounding the $J=O(\log\log m)$ lower levels separately would cost an
extra factor of $J$. We carry one weight vector across the even lower
levels and another across the odd ones. On $q$ interacting coordinates
the total weight in each vector grows by at most a factor of three
per level. The load bound is proportional to
\[
       \log(q3^J)=\log q+J\log 3.
\]
Thus it suffices to keep $q$ polylogarithmic across all lower levels.

\paragraph{Using the distribution to choose the lists.}
Within a small group, internal jobs can only have short lists.
Fix a set of anchors that the lists allow to interact. We want a
random batch of their short-list jobs to admit a constant-load
schedule. By LP duality, a large fractional optimum admits prices
of total mass one under which even the cheapest options have large
total cost. We limit the rate of jobs for which every option is
expensive. The prices may depend on the sample, but once we discretize
anchor prices, a few tagged jobs suffice to recover enough of the
machine prices to test the remaining jobs. Adding a backup may connect
previously unrelated anchors, so we update the lists and the sets to
be tested together (Section~\ref{sec:guarantee} and
Appendix~\ref{app:listproofs}).

\paragraph{From fixed sets to random groups.}
A group that closes has already shown evidence of overload or
conflicts. To avoid conditioning on this evidence, we generate
independent candidate Poisson streams for different roles of a job.
Given activations and candidate contacts, a hypothetical record of
when and where groups close determines the groups to test while
leaving the internal streams unexposed. Adapting the witness-tree
method~\cite{bpss,voe}, we sum over records and trees connecting
the anchors to bound component sizes and promotion probabilities
(Section~\ref{sec:histories}).

\paragraph{The last level.}
The number of candidate sets we have to inspect can grow exponentially
with the search budget. We keep this budget sublogarithmic by retiring
a lower component early and sending all its anchors to a final level.
There are no closures at this level. In the analysis, we can therefore
expose its final groups without looking at any of its internal
candidate streams. A single constant-load schedule for the entire
stream may fail too often to take a union bound over all components.
Instead we cut the stream whenever its offline optimum first exceeds a
constant. With high probability every component needs only
$O(\log\log m)$ such intervals, which suffices for the weight
argument (Section~\ref{sec:topsection}).

\paragraph{Organization.}
Section~\ref{sec:setup} reduces the analysis to a normalized Poissonized
attempt (Proposition~\ref{prop:attempt}) and constructs the default
routes and anchors (Lemma~\ref{lem:private}). Section~\ref{sec:alg}
specifies the fixed-scale online algorithm together with the backup-list
guarantee (Lemma~\ref{lem:lists}, proved in
Appendix~\ref{app:listproofs}). Section~\ref{sec:proof} proves
Proposition~\ref{prop:attempt}, and Section~\ref{sec:scaling} removes
the known-scale assumption via scale-doubling restarts to complete the
proof of Theorem~\ref{thm:main}. Appendices~\ref{sec:private}--\ref{app:scale}
contain the deferred constructions, proofs, explicit constants, and
running-time analysis.

\subsection{Related Work}\label{sec:related}

In the classical two-choice process of Azar et al.~\cite{abku}, each job
samples two machines independently and uniformly and joins the less
loaded one. Kenthapadi and Panigrahy~\cite{kp} studied the corresponding
rule when each pair is an edge drawn uniformly from a regular graph.
Bansal et al.~\cite{bpss} showed that even mild irregularity can lead to
large greedy loads and gave an optimal $O(\log\log m)$-competitive
algorithm for arbitrary known base graphs. We build on their idea of
reserving greedy comparisons for overflow jobs.

For unit jobs with more choices, the eligible sets form a hypergraph.
For $m$ unit jobs on $m$ machines, Godfrey~\cite{godfrey} proved that
greedy with random tie-breaking achieves constant maximum load with high
probability when the random sets are large and balanced. Greenhill,
Mans, and Pourmiri~\cite{gmp} studied how many of these choices a job
needs to inspect: under size and balance conditions together with a
bound on how frequently pairs co-occur, probing two random choices per
job suffices for an $O(\log\log m)$ maximum load over a linear number of
arrivals with high probability. In our setting the distribution may
concentrate arbitrarily on a few machines, so we compete against the
offline optimum of the realized sequence.

Under adversarial arrivals, the $O(\log m)$ competitive ratio for
restricted assignment~\cite{anr} and unrelated machines~\cite{aspnes}
was recently extended by Chen, Im, and Sirri~\cite{cis} from makespan to
an $O(\log m)$ upper bound for every monotone symmetric norm of the load
vector (tight in general by makespan) by adapting the exponential
potential to the chosen norm.

In the random-order model, Gupta and Molinaro~\cite{gm16} and
Molinaro~\cite{mol} gave near-optimal guarantees when processing times
are sufficiently small relative to the optimum. For arbitrary processing
times, Im et al.~\cite{im} obtained an $O(\log m/\log\log m)$
competitive ratio alongside their $\Omega(\sqrt{\log m})$ lower bound,
and Cheng et al.~\cite{cfpt} and Wang, Xu, and Zhang~\cite{wxz}
subsequently achieved the optimal $O(\sqrt{\log m})$ ratio.
Algorithmically, Cheng et al.\ use prices computed from the observed
prefix to select a primary machine and a short list of alternatives,
whereas Wang, Xu, and Zhang use offline schedules on successive prefixes
and handle large exceptional jobs separately on short candidate lists.
In contrast, we prepare per-level backup lists offline from the
distribution table and test how well they serve random batches.

The form of advance information also matters. Lattanzi et
al.~\cite{llmv} used predicted machine weights to guide fractional
assignments under restricted eligibility. Li and Xian~\cite{lx}
extended this approach to unrelated machines by also predicting
dual prices.

An algorithm may also see a random sample of a fixed input in advance.
For restricted assignment, Argue et al.~\cite{afgs} used a random
sample to schedule the remaining jobs with a near-optimal guarantee
up to an additive term. Gupta and Molinaro~\cite{gm26} gave a
near-optimal guarantee for the full input on unrelated machines when
the optimum is sufficiently large. Faw, Singla, and Wang~\cite{fsw}
also studied independent jobs drawn from possibly different
distributions. With one independent sample per job, they obtain a
makespan close to the expected optimum with high probability when
that optimum is sufficiently large relative to the job sizes.
In the i.i.d.\ setting this amounts to $T$ training samples.

For offline scheduling on unrelated machines, Lenstra, Shmoys,
and Tardos~\cite{lst} gave a $2$-approximation by rounding a
fractional assignment. Shmoys and Tardos~\cite{st} ordered jobs on
each machine by decreasing processing time to control the load added by
rounding. We use the same ordering in Appendix~\ref{sec:private-proof}
to round both private assignments and comparison schedules.

\section{Preprocessing and Fixed-Scale Reduction}\label{sec:setup}

We analyze one \emph{attempt} at a fixed scale, measuring all costs
in units of that scale. Section~\ref{sec:scaling} turns the resulting
high-probability guarantee into a bound in expectation without knowing
the right scale in advance.

Throughout Sections~\ref{sec:setup}--\ref{sec:proof} and
Appendices~\ref{sec:private}--\ref{app:listproofs} we take $m$ to be
sufficiently large. All asymptotic probability bounds are uniform in
$T$ and in the distribution subject to the hypotheses stated.
Appendix~\ref{sec:private} specifies the absolute constants.
Section~\ref{sec:together} handles bounded $m$.

\subsection{Fixed-Scale Normalization and Poissonization}\label{sec:norm}

The full algorithm sends zero-cost jobs and a rare tail of very
large jobs to fastest machines and rounds the remaining processing
times (Section~\ref{sec:restart}). A job whose rounded minimum exceeds
the current scale is an \emph{outlier}. It goes to a fastest machine
and triggers a restart at a larger scale on the unseen suffix.

To bound the chance that an attempt fails before the first outlier,
we analyze it in isolation, replacing outliers, zero-cost jobs and
tail jobs by \emph{empty slots}. On every other row discard entries
above the scale, divide the rest by the scale and combine identical
rows by adding their probabilities. A draw from this \emph{normalized
table} is empty or a type $c\in((0,1]\cup\{\infty\})^m$ with a finite
entry. Empty slots leave the state unchanged, and dispatch decisions
do not depend on the remaining horizon.

Counts in $T$ draws are dependent. Let $\Poi(\lambda)$ denote the Poisson distribution with mean $\lambda$. For the \emph{analysis only},
take $\Poi(2T)$ draws and discard empty slots. In this
\emph{Poissonized} sample, nonempty types arrive as independent
Poisson processes on $[0,1]$ with rates
\[
 \lambda_c := 2T\Pr(c),
\]
where $\Pr(c)$ is the unconditional probability per draw. We use
these rates both to build the lists and to analyze candidate streams.
Failure persists on every extension, so its probability on $T$ slots
is at most twice that on the Poisson sample. Indeed, for an independent
$X\sim\Poi(2T)$, $\Pr(X<T)\le2^{T-1}\E[2^{-X}]=2^{T-1}\ee^{-T}<1/2$.

Once the cost scale in original processing-time units reaches a constant
multiple of $\E[\OPT_T]$ (verified in Section~\ref{sec:restart}, where
it is parameterized as $\Delta g$ on a rounded grid), the offline
optimum $\OPT_{\Poi}$ of the normalized Poisson sample satisfies
\begin{equation}\label{eq:pois-opt}
 \E[\OPT_{\Poi}]\le20.
\end{equation}
An attempt runs deterministic preprocessing and then serves jobs
online until completion or an abort. In particular it aborts if any
machine's load exceeds $C_{\mathrm{stop}}\log\log m$ for an absolute
constant $C_{\mathrm{stop}}$. Sections~\ref{sec:defaults}--\ref{sec:proof}
and Appendix~\ref{app:listproofs} establish the following guarantee.

\begin{proposition}\label{prop:attempt}
Under~\eqref{eq:pois-opt}, preprocessing succeeds, and with probability
$1-o(1)$ the attempt serves the entire Poisson sample without aborting
while keeping every machine's physical load at most
$C_{\mathrm{stop}}\log\log m$.
\end{proposition}

\subsection{Default Routes and Anchors}\label{sec:defaults}

In graph balancing with unit two-choice jobs, orienting the base graph
gives every edge a default endpoint of bounded expected load, letting
each vertex absorb initial arrivals up to a threshold before invoking
greedy comparisons~\cite{bpss}. Extending this preprocessing to
unrelated machines raises two obstacles: frequent multi-choice types
cannot share a single default, and unequal job sizes separate
low-variance types from those needing online fallback.

We will use two fractional assignments. The algorithm computes the
first, $f$, from the normalized table. Its rows are distributions on
eligible machines and its mean load $\sum_c\lambda_c c_i f_{ci}$ on
each machine is $O(1)$ (Appendix~\ref{sec:private-proof}; throughout,
load sums run over eligible entries).

The second assignment, $x$, is used only in the proof. Choose an
optimal offline schedule for each Poisson realization. Divide the
expected number of type-$c$ jobs assigned to $i$ by $\lambda_c$ to
obtain $x_{ci}$. By~\eqref{eq:pois-opt},
\begin{equation}\label{eq:mean}
 \sum_i x_{ci}=1\quad\text{for every type }c,\qquad
 \sum_c\lambda_c c_i x_{ci}\le20\quad\text{for every machine }i .
\end{equation}
The mean bounds alone would allow us to construct the default routes.
Later, in Appendix~\ref{app:bad}, we will also need to count jobs
that an optimal schedule sends outside their backup lists on the
\emph{same} realization. This is why we keep track of the origin of
$x$.

Rounding a high-rate row of $f$ to a single default can blow up its mean
load ($m$ identical unit jobs eligible everywhere incur load $m$ on one
default versus load $1$ by cycling). We therefore deterministically
round $f$ in two regimes (Appendix~\ref{sec:private-routes}): each
\emph{low-rate type} ($\lambda_c\le1$) gets a single default machine,
whereas each \emph{high-rate type} ($\lambda_c>1$) scales its fractions
by $\lceil\lambda_c\rceil$ and rounds them to integer counts summing to
$\lceil\lambda_c\rceil$, defining a deterministic \emph{cycle} of length
$\lceil\lambda_c\rceil$ (allowing machine repetitions). For types
that retain an anchor after preprocessing, a \emph{private assignment}
sends the job to its default or to the next machine in its cycle.
This includes every comparison in which the anchor wins. Only private
assignments advance a retained cycle. A cycle used as a direct route
advances on every arrival of its type.

We represent these default routes by virtual \emph{anchor} vertices
$a(c)$ with \emph{private costs} $b_c\in(0,1]$:
\begin{itemize}
\item All low-rate types rounded to the same machine $i$ share one
anchor, paying private cost $b_c:=c_i$.
\item Each cyclic type gets its own anchor, paying private cost
$b_c:=1/\lambda_c$. Its expected private work would be $1$ if it ran
every arrival privately.
Here $b_c$ measures progress around the cycle. The physical machine
$i$ that receives the job incurs $c_i$. If a complete cycle adds
$W_{ci}$ work to machine $i$, then $r$ private
assignments add at most
\[
  \left\lceil\frac{r}{\lceil\lambda_c\rceil}\right\rceil W_{ci}
  \le (1+rb_c)W_{ci}
\]
to $i$, even if other assignments interrupt the cycle. The rounding
ensures that $\sum_c W_{ci}$ over cyclic types is bounded by a
constant, so it suffices to bound private work at each anchor.
\end{itemize}

Finally, unequal job sizes let low-variance types bypass online
comparisons altogether: compare a default receiving $\Poi(1)$ unit jobs
with one receiving $\Poi(h)$ jobs of size $1/h$; both have mean $1$, yet
the second has variance $1/h$ and concentrates tightly around its mean.
We therefore route low-rate types of default cost at most $1/\log m$,
together with sufficiently low-jump cyclic types, \emph{directly} along
their default or cycle throughout (Appendix~\ref{sec:private-routes}
gives the exact routing test). Every remaining (anchored) type has
$b_c>1/\log m$, which combined with $O(1)$ expected private work per
anchor immediately bounds each anchor's arrival rate by $O(\log m)$.

\begin{lemma}[Default routes and anchors]\label{lem:private}
Under~\eqref{eq:pois-opt}, a deterministic procedure partitions the
nonempty job types into direct routes and anchored types so that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Direct routes incur maximum load $O(1)$ across all machines,
except with probability $O(m^{-20})$.
\item There are $O(m\log m)$ anchors in total, and each anchored type
$c$ receives an anchor $a(c)$ and private cost $b_c$ satisfying
\begin{equation}\label{eq:anchor}
 \frac{1}{\log m}<b_c\le1,\qquad
 \sum_{c:\,a(c)=a}\lambda_c b_c=O(1),\qquad
 \sum_{c:\,a(c)=a}\lambda_c=O(\log m)
\end{equation}
for every anchor $a$.
\item On every arrival sequence, if no anchor incurs more than $u$
private work, all private assignments add at most $O(1+u)$ load to any
machine.
\end{enumerate}
\end{lemma}

The proof of Lemma~\ref{lem:private} (with explicit constants) appears
in Appendix~\ref{sec:private}; whenever the procedure succeeds at an
arbitrary scale, the deterministic bounds in~(ii) and~(iii) still hold.
Only anchored types enter Sections~\ref{sec:alg}--\ref{sec:proof} and
Appendix~\ref{app:listproofs}. We treat every anchor and every physical
machine as distinct vertices, even when an anchor sends all of its
private jobs to that machine.

\section{The Online Algorithm at a Fixed Scale}\label{sec:alg}

Consider a job whose anchor has already served more than its share of
private work. The algorithm can either continue to use the anchor or
turn to a backup machine. We first explain how to compare these options
given the lists (Section~\ref{sec:state}). We then specify what the
lists must guarantee (Section~\ref{sec:guarantee}) and give the complete
dispatch rule (Section~\ref{sec:dispatch}).

\subsection{Core Rule: Adaptive Menus and Multiplicative Weights}\label{sec:state}

Every anchor starts \emph{inactive}. It serves arrivals privately until
its cumulative private work first reaches $10^5 y_0$, where
$y_0=\Theta(\log\log m)$ is specified in Section~\ref{sec:guarantee}.
The job crossing the threshold is still served privately. Subsequent
jobs arrive at an \emph{active} anchor. Since the mean private work under
the default rule is $O(1)$ and each job adds at most $1$, the
probability of activation is at most $\exp(-\Omega(y_0))$.

An anchor enters level~$0$ on activation and can only move up.
There are $J$ \emph{lower levels} $0,\ldots,J-1$ and one \emph{top
level} $J$, with $J=O(\log\log m)$. At each level $j\in\{0,\ldots,J\}$,
preprocessing equips every anchored type $c$ with an ordered
\emph{backup list} $F_j(c)$ of at most $k=\lceil\log^6 m\rceil$ distinct
eligible machines, forming its \emph{full menu} $F_j(c)\cup\{a(c)\}$
(cost $c_i$ on machine $i\in F_j(c)$ and private cost $b_c$ on anchor
$a(c)$).

At each level we partition the copies of all anchors and machines
into \emph{groups}, initially one singleton per anchor and one per
machine. Groups at the same level can merge, and an
anchor's copy stays in its group even after the anchor advances.
We write $a$ for the anchor's copy at the level under discussion
and $(i,j)$ for a machine copy.

For now, suppose every listed machine is available for comparison.
This is the rule we will use at the top level once tiny and diffuse
entries have been dealt with. At lower levels we will also allow a
machine to serve a few jobs directly before it participates in
comparisons. Consider a job of type $c$ at an active anchor $a=a(c)$
at level $j$.
\begin{itemize}
\item If $F_j(c)$ contains any machine outside $a$'s level-$j$ group,
let $i$ be the first such machine in list order. Merge the level-$j$
groups of $a$ and $(i,j)$ and compare only the pair $\{a,i\}$
(Figure~\ref{fig:menus}). Because each such \emph{merge job} joins two
distinct groups, the merge jobs at level $j$ form a forest, which always
admits an offline schedule of load~$1$ regardless of omitted options.
\item Otherwise, every machine in $F_j(c)$ already lies inside $a$'s
level-$j$ group. Call the job \emph{internal} and compare its full menu
$F_j(c)\cup\{a\}$ without enlarging the group.
\end{itemize}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 v/.style={circle,draw=navy,fill=white,minimum size=6.8mm,inner sep=1pt},
 sel/.style={v,draw=teal,fill=teal!9,thick},
 grp/.style={draw=navy!65,dashed,rounded corners=4mm,fill=navy!3}]
\begin{scope}
 \node[font=\small] at (1.85,1.08) {Earlier arrival};
 \draw[grp] (-.62,-.59) rectangle (2.47,.59);
 \draw[grp] (3.08,-.59) rectangle (4.32,.59);
 \node[v] (u) at (0,0) {$i_1$};
 \node[sel] (a) at (1.85,0) {$a$};
 \node[sel] (z) at (3.7,0) {$z$};
 \draw[thick,teal] (a)--(z);
 \node[font=\small] at (1.85,-1.02) {Merge on $\{a,z\}$};
\end{scope}
\draw[-{Stealth[length=2.2mm]},navy,thick] (4.64,0)--(5.72,0);
\begin{scope}[xshift=6.65cm]
 \node[font=\small] at (1.85,1.08) {Later arrival};
 \draw[grp] (-.62,-.59) rectangle (4.32,.59);
 \node[sel] (u2) at (0,0) {$i_1$};
 \node[sel] (a2) at (1.85,0) {$a$};
 \node[sel] (z2) at (3.7,0) {$z$};
 \draw[thick,teal] (u2)--(a2)--(z2);
 \node[font=\small] at (1.85,-1.02) {Compare $\{a,i_1,z\}$};
\end{scope}
\end{tikzpicture}
\caption{Two arrivals with backup list $(i_1,z)$ when both machines are
available for comparison. Dashed outlines show the groups before each
arrival. Once $z$ joins $a$'s group, the next comparison includes $i_1$
as well.}
\label{fig:menus}
\end{figure}

We distinguish \emph{main jobs}, assigned by multiplicative-weight
greedy, from \emph{direct assignments}, which leave all weights
unchanged. Given a main job's actual menu $H$ (the anchor alone, a
merging pair $\{a,i\}$, or the full menu $F_j(c)\cup\{a\}$), write $c_v$
for the job's cost on vertex $v\in H$ ($b_c$ on anchor $a$, $c_i$ on
machine $i$). Weighted greedy picks a vertex and updates its weight by
\begin{equation}\label{eq:mw}
 v^*\in\arg\min_{v\in H} c_v w_v,\qquad
 \Delta w=\frac{c_{v^*}w_{v^*}}{\sigma},\qquad
 w_{v^*}\gets w_{v^*}+\Delta w,
\end{equation}
for a sufficiently large constant step size $\sigma>0$ (fixed in
Section~\ref{sec:dispatch}).

On a fixed vertex set we could detect congestion by waiting for
the total weight to double. Here a group grows, and a new participant
may already have a large weight. Each lower group therefore keeps a
\emph{balance}, initially zero. Mergers add the balances. For a main
job, first make any prescribed merger so the menu $H$ lies in one
group, then proceed as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $v\in H$ appearing on a main menu at level $j$ for the
first time, add its current weight $w_v$ to the balance.
\item Apply~\eqref{eq:mw} and subtract the increment $\Delta w$.
\item If the balance is now nonpositive, \emph{close} the group.
Freeze the group, mark every machine copy in it closed, and promote
every member anchor still at level $j$ to level $j+1$.
\end{enumerate}
With $A$ the sum credited in step~(i), the balance is $A-\sum\Delta w$,
including all updates inherited through mergers \emph{at this level},
even for participants that have since advanced. We check it only
after main jobs, so a group formed entirely by direct service stays
open at balance zero. Level $J$ uses~\eqref{eq:mw} without a balance test.

Section~\ref{sec:certify} shows that a closure certifies makespan
at least $\sigma/2$ on the menus used, yet even the closing update
leaves $A+\sum\Delta w\le3A$. To carry this bound across levels,
comparisons using a given weight must occur in nondecreasing level
order. Two anchors at consecutive levels may need the same machine,
so we keep separate weight vectors for even and odd lower levels
and a third for level $J$. Within each vector every anchor and
physical machine has one coordinate shared by all its copies in
that vector. All weights start at one. Section~\ref{sec:dispatch}
enforces the required order.

\subsection{Choosing the Backup Lists}\label{sec:guarantee}

Assigning each merge edge to its child gives load at most one per
level. The difficulty lies in repeated arrivals after groups join.

Consider $n$ independent draws from $n$ equiprobable types, each with
its own default and the same $n$ other eligible machines, all at unit
cost. With all choices available the optimum is one. If every type
lists the same single backup, it appears on all $n$ lists in the
sample. Giving each type a distinct backup cuts the expected number
of appearances per backup to one, but $r$ arrivals of one type then
force load at least $r/2$.

We seek lists that accommodate repeated arrivals while limiting how
many anchors can interact through a machine. In the Poissonized model
we cap the expected work \emph{offered} to $i$,
$\sum_{c:\,i\in F_j(c)}\lambda_c c_i$, at $\ee^{y_j}$. This counts
every listing, even for jobs that never reach level $j$. Higher
levels allow more offered work in exchange for a stronger guarantee
against overload. Set
\begin{gather*}
 k=\lceil\log^6 m\rceil,\qquad \tau=(\log m)^{-10},\qquad
 y_j=2^j y_0,\qquad y_0=\Theta(\log\log m),\\
 J=\min\!\left\{j\ge0:y_j\ge
                \frac{\log m}{(\log\log m)^{1/4}}\right\}.
\end{gather*}
The constant in $y_0$ is fixed in Appendix~\ref{sec:private}.
The choice of $J$ keeps $\exp(O(y_J))$ subpolynomial in $m$.
A list, its type and its jobs are \emph{short} at level $j$ if
$|F_j(c)|<k$ and \emph{long} otherwise. An internal job has its
entire list in its group. We will show that the groups of interest
contain fewer than $k$ machine copies, so only short jobs can be
internal there.

Which of these jobs will be internal depends on the arrival order.
For each set of anchors that might form a group, we therefore ask
for a schedule of \emph{all} their short jobs in a fresh sample.
We first describe how to find the sets worth testing.

\paragraph{Which anchors can meet?}
Testing all small sets of anchors would be too expensive. We use
the lists to identify possible connections. Section~\ref{sec:dispatch}
handles \emph{tiny} entries ($c_i\le\tau$) and sufficiently rare
alternatives without joining groups. To measure rarity, write
\[
 \lambda_{ai}^{(j)}
 :=\sum_{\substack{c:\,a(c)=a,\,i\in F_j(c)\\ c_i>\tau}}\lambda_c .
\]
Call $(a,i)$ \emph{heavy} at level $j$ if
$\lambda_{ai}^{(j)}\ge2^{-y_j}$ and \emph{diffuse} otherwise.
This rate counts every nontiny listing, even on a row that also
contains a tiny entry.

Only heavy pairs can join groups. In a single bipartite \emph{search
graph} on anchors and physical machines, include both $a\to i$ and
$i\to a$ labeled by $j$ for each such pair at each level. An edge's
cost reflects the number of possible next vertices. The two directions
differ because~\eqref{eq:anchor} and the offered-work cap give
\[
 \sum_i\lambda_{ai}^{(j)}=O(k\log m),\qquad
 \sum_a\lambda_{ai}^{(j)}\le \tau^{-1}\ee^{y_j}.
\]

Each edge costs $\log\log m$ to account for polylogarithmic factors,
including the choice of level. A reverse step from $i$ costs an
additional $y_j$. For enumeration we count the possible targets,
at most $\tau^{-1}\ee^{y_j}2^{y_j}$ at level $j$. In the probability
calculation each target carries its arrival rate, so the same
charge gives $\ee^{-y_j}\sum_a\lambda_{ai}^{(j)}\le\tau^{-1}$.

From an anchor, frequent targets are few. To distinguish the many
rarer ones we charge an additional amount proportional to the
logarithm of the inverse rate, rounded down as follows.
\begin{equation}\label{eq:fwd-cost}
 \mathrm{fwd}_j(a,i)
 :=\max\!\left\{0,\left\lfloor
   \frac{\log_2(1/\lambda_{ai}^{(j)})-100\log_2\log m}{200}
 \right\rfloor\right\}.
\end{equation}
For a heavy pair write $d=\mathrm{fwd}_j(a,i)$. By the cutoff
$2^{-y_j}$ and~\eqref{eq:fwd-cost},
\begin{equation}\label{eq:fwd-rate}
\begin{aligned}
 \mathrm{fwd}_j(a,i) &\le y_j/100,\\
 \mathrm{fwd}_j(a,i)>0\quad &\Longrightarrow\quad
 \lambda_{ai}^{(j)}\le(\log m)^{-100}\,2^{-200\,\mathrm{fwd}_j(a,i)} .
\end{aligned}
\end{equation}
For $d>0$ the upper rate bound absorbs the factor $\ee^{5d}$ in
Section~\ref{sec:histories}. To count targets we need the opposite
inequality. Even for $d=0$, the expression inside the floor is less
than $d+1$, so $\lambda_{ai}^{(j)}>(\log m)^{-100}2^{-200(d+1)}$.
Dividing the rate sum at $a$ by this lower bound gives at most
$O(k\log m)(\log m)^{100}2^{200(d+1)}$ targets of additional cost $d$.
Including the edge fees, there are at most $\exp(O(R))$ outward
trees of cost at most $R$ from a fixed root (Appendix~\ref{app:time}).

We will need to find all candidate groups containing a given anchor.
This is why the next definition allows us to start at any member.

\begin{definition}[Tested block]\label{def:tested-block}
With respect to backup lists $\{F_j(c)\}$, a nonempty set of anchors is
a \emph{tested block} if from \emph{every} anchor in the set there is a
directed outward tree in the search graph reaching the entire set at
total edge cost at most $256y_J$ (different roots may use different
trees, and intermediate vertices outside the set are allowed).
\end{definition}

Every nonempty subset is again a tested block, since the omitted
vertices may serve as intermediates. To find the blocks containing
$a$, enumerate trees from $a$, take subsets of their anchors, and
check the other roots. Each tree has at most $256y_J/\log\log m$
edges, giving $\exp(O(y_J))$ candidates per anchor.
Section~\ref{sec:roots} shows that the anchors of each closing
lower group form a tested block.

\paragraph{The guarantee for a fixed set.}
Fix a level $j$ and an anchor set $U$. Draw independent
$\Poi(\lambda_c)$ counts of \emph{all} short types with $a(c)\in U$,
including jobs the algorithm might serve elsewhere. Let
$\OPT_{\mathrm{short}}$ be the minimum integral makespan on their
full menus, with cost $b_c$ at the anchor and $c_i$ at each listed
machine $i$. These are distinct vertices. A schedule for this sample
works for any subset by deletion. Section~\ref{sec:histories} explains
how to use this observation when the arrivals select the group.

Even one anchor may overload its lists if all eligible options are
already present. We allow a small exceptional set $Z_j$ and abort
the attempt if any of its anchors enters level $j$.
\begin{lemma}[Backup lists]\label{lem:lists}
There is an absolute constant $D_0>0$ such that under~\eqref{eq:pois-opt},
we can jointly construct the backup lists $F_j(c)$ and exceptional sets
$Z_j$ for all levels $j\in\{0,\ldots,J\}$ so that for every $j$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every machine $i$,
\begin{equation}\label{eq:traffic}
 |Z_j|\le\ee^{y_j},\qquad
 \sum_{c:\,i\in F_j(c)}\lambda_c c_i\le\ee^{y_j}.
\end{equation}
\item For every fixed set of $t\ge1$ anchors covered by $b\ge1$ tested
blocks in the final search graph, each disjoint from $Z_j$, the
independent sample just defined satisfies
\begin{equation}\label{eq:pressure}
 \Pr\{\OPT_{\mathrm{short}}>D_0\}
 \le\exp\!\left(10t-\frac{10^5 y_j}{\log(2b)}\right).
\end{equation}
\end{enumerate}
\end{lemma}

At lower levels we use~\eqref{eq:pressure} with $b=1$. At the top,
several retired components can join. Even disjoint blocks may use
the same machines, so superimposing their schedules could multiply
the load by $b$. Lemma~\ref{lem:lists} gives a \emph{single} schedule
of load $D_0$ for the union, with the cover size entering only the
failure probability; the factor $\ee^{10t}$ comes from discretizing
anchor prices and is paid for by the rarity of $t$ activations.

\paragraph{Proof overview of Lemma~\ref{lem:lists}.}
To certify~\eqref{eq:pressure} directly from the distribution table, we
assign nonnegative prices $(\alpha_a,\beta_i)$ of total sum at most $1$
to anchors and machines, define a job's \emph{score} as its minimum
priced work on its full menu, and cap the arrival rate of high-scoring
short rows across dyadic tests on every nonexceptional tested block. By
LP duality and deterministic rounding (Lemma~\ref{lem:rounding}),
bounding the total score bounds $\OPT_{\mathrm{short}}$. Although the
witnessing prices depend on the realized sample, discretizing the $t$
anchor prices leaves $\exp(O(t))$ choices, and a small multiset of
greedy-marked jobs reconstructs machine prices preserving half of every
high score; summing over candidate marks via the Poisson counting
identity upgrades single-test bounds to random batches without
union-bounding over $m$ (Appendix~\ref{app:batch}).

To construct the lists across all levels jointly, we maintain one
dynamic search graph and a queue of tested blocks, adding each newly
qualifying block once as purchases create new heavy pairs or lower
forward costs. Each dequeued block is processed at every level where it
avoids $Z_j$ in $2k+1$ sweeps over a finite universal family of
$\exp(O(y_J))$ tests (Lemma~\ref{lem:universal}). Whenever a test
captures too much surviving rate, continuous \emph{water-filling} trades
off buying cheapest omitted machines against declaring an anchor
exceptional using persistent multiplicative purchase prices
$\pi_0,\ldots,\pi_m$; because each short row can buy at most $k$
options, $2k+1$ sweeps eliminate every violation
(Appendix~\ref{sec:sweeps}). Finally, under~\eqref{eq:pois-opt},
charging rows frequently routed outside their lists to the reference
schedule~\eqref{eq:mean} and hitting blocks dominated by the remaining
rows with a small anchor set bounds total spending, establishing both
caps in~\eqref{eq:traffic} (Appendix~\ref{app:bad}).

\subsection{Coordinating the Levels and Dispatching a Job}\label{sec:dispatch}

We must keep each closing group within a tested block while
coordinating comparisons across levels. Copies $(i,j)$ and $(i,j+2)$
with $j+2<J$ share a weight. Once the higher copy enters a
comparison, the lower one must stay out of all later comparisons.
How can we enforce this without linking every anchor that sends
a small job to $i$?

\paragraph{Groups and lower components.}
A group determines the comparison menus and the balance at one level.
To track connections across levels below $J$, we maintain a second
partition into \emph{lower components}. Its vertices are the anchors
(one per anchor across all lower levels) and the machine copies
$(i,j)$ for $j<J$.
Initially every vertex is a singleton. Merging lower groups also
merges their components. Linking copies across levels merges only
components, so groups in the same component can still have separate
balances. Promoting an anchor leaves its old group intact and does
not join groups at the new level. A component and its copies are
\emph{live} until \emph{retirement}, when all its anchors move to $J$.

\paragraph{Which jobs connect groups?}
At an active anchor $a$, we first look for a tiny entry anywhere
on $F_j(c)$, then for a diffuse pair, using list order within each
class. Tiny jobs and top-level diffuse jobs go directly to the
selected machine. Below $J$, each copy $(i,j)$ has one \emph{diffuse
slot}. The first diffuse proposal takes the slot permanently and
runs on $i$. Each later proposal is a \emph{diffuse conflict} and
uses the singleton comparison $\{a\}$, affecting the group's balance.
The slot is independent of the copy's status and can be used even
after closure or retirement. Thus a diffuse proposal never requires
a merger.

The remaining lists consist entirely of nontiny heavy options and
may be empty. At $J$ we use Section~\ref{sec:state} directly.
Below $J$ each copy has three permanent flags, \emph{ever-shared},
\emph{closed} and \emph{retired}, initially false. A live copy that
has not closed is \emph{open}. An open copy is \emph{local} until
it first shares and \emph{shared} thereafter. Only open shared
copies can enter lower-level comparisons.

Scan the lower-level list in order, skipping only open shared copies
in $a$'s group. If none remain, compare the full menu as an internal
job. Otherwise \emph{contact} the first remaining copy. If it is
open and shared, it lies outside the group, so merge the groups
and compare $\{a,i\}$. A local copy is contacted even inside
$a$'s group. A top-level merge also counts as a heavy contact.
Only a heavy contact makes a copy \emph{touched}.

\paragraph{Why delay sharing?}
An anchor may have many rare targets. Linking a copy across
levels on first contact could incur a large forward cost for a
machine seen only once. Instead, a local copy serves the job
directly on $i$ and adds $c_i$ to its local work $u_{i,j}$,
initially zero. This joins the groups and their lower components
if distinct, changes no weight and adds no edge to the comparison
forest. The copy shares if $\mathrm{fwd}_j(a,i)=0$ or the updated
$u_{i,j}>1$. It serves at most two units locally.

Each live component $C$ has a budget $s_C$, initially zero.
Mergers add budgets. When $(i,j)$ shares, add $\mathrm{fwd}_j(a,i)$
exactly when $a$ and $(i,j)$ were in the same lower component
\emph{before} the merger. A positive charge defines a \emph{charged
service}.

The search tree in Section~\ref{sec:roots} must reach all anchors
and ever-shared copies. At positive forward cost, sharing requires local
work above one. Since $c_i\le1$, the copy was touched earlier.
If the copy lies in another component, that component has already
reserved credit for entering through it.
Within one component, sharing adds a required destination without
bringing in new budget, even if the two groups were distinct.
We therefore charge for the forward step in this case. The earlier
contact also lets us locate the copy without using the charged
arrival in the probability tree (Section~\ref{sec:histories}).

After charging, link the copy permanently to all ever-shared
lower copies of $i$, including closed and retired ones.
A retired link causes immediate retirement. Otherwise merge the
linked components and let $h$ be the highest ever-shared lower
level of $i$. Close every ever-shared copy at level $j'\le h-2$,
possibly including the new one. This closes individual copies
without changing groups, balances or anchor levels. A lower copy
still local will face the same check when it shares, before its
first comparison. Comparisons thus use each weight in nondecreasing
level order within its parity. The gap of two levels also ensures
$y_h\ge4y_{j'}$ for the promotion argument in Section~\ref{sec:roots}.

A contact with a closed or retired copy is served privately without
a weight update. A retired copy takes precedence and retires the
caller's entire component. A closed live copy joins only the lower
components and promotes $a$ alone to $j+1$ (Figure~\ref{fig:share}).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 heading/.style={font=\small\bfseries},
 quarter/.style={draw=navy!75,fill=navy!6,minimum width=7.4mm,
                 minimum height=6.8mm,inner sep=0pt,font=\footnotesize},
 flow/.style={-{Stealth[length=2mm]},thick,teal},
 outcome/.style={align=center,inner sep=2pt}]
 \node[heading] at (1.48,1.58) {After four jobs};
 \node[heading] at (5.83,1.58) {After five jobs};
 \node[heading] at (13.30,1.58) {Sixth job};
 \foreach \k in {0,...,3}{
  \node[quarter] at ({.37+.74*\k},.25) {$1/4$};
  \node[quarter] at ({4.35+.74*\k},.25) {$1/4$};}
 \node[quarter,fill=teal,draw=teal,text=white] at (7.31,.25) {$1/4$};
 \draw[flow] (3.12,.25) -- (3.82,.25);
 \node at (1.48,-.55) {$u_{i,j}=1$, local};
\node at (5.83,-.55) {$u_{i,j}=5/4$, ever-shared};
 \draw[teal,thick] (7.84,.25) -- (8.24,.25);
 \draw[flow,rounded corners=3pt] (8.24,.25) |- (11.16,.69);
 \draw[flow,rounded corners=3pt] (8.24,.25) |- (11.16,-.72);
 \node[above] at (9.70,.69) {$h=j+1$};
 \node[below,font=\footnotesize] at (9.70,.69) {$(i,j)$ stays open};
 \node[above] at (9.70,-.72) {$h\ge j+2$};
 \node[below,font=\footnotesize] at (9.70,-.72) {$(i,j)$ closes};
 \node[outcome] at (13.30,.69) {Skip $(i,j)$ and compare\\$\{a,i\}$ internally};
 \node[outcome] at (13.30,-.72) {Serve privately and\\promote $a$ alone};
\end{tikzpicture}
\caption{Six consecutive jobs at active anchor $a$ have $F_j(c)=(i)$,
$c_i=1/4$ and a heavy pair $(a,i)$ of positive forward cost.
Initially $(i,j)$ is untouched and $j<h<J$. Assume no retirement.
The first job joins the components, so the fifth incurs the sharing
charge. A fifth contact from another component would incur no charge.
The sixth job uses the full menu if $h=j+1$ and promotes $a$ if
$h\ge j+2$.}
\label{fig:share}
\end{figure}

\paragraph{When to retire.}
Activation adds $20y_0$ per anchor and a balance closure adds
$20y_j$ once per group, however many anchors advance. Including
edge fees, we can reach all anchors of $C$ from any of them at cost
at most $2s_C$ (Section~\ref{sec:roots}). To keep them in one tested
block, retire $C$ if $s_C\ge8y_J$ after settling links and closures.
An ordinary promotion to $J$ already forces this inequality
(Lemma~\ref{lem:credits}). Attachment to a retired copy forces
immediate retirement at any budget. It adds no charge of its own
and preserves any charge for the service that triggered sharing.

Retirement freezes the lower groups, marks their machine copies
retired and moves all anchors to $J$ (Figure~\ref{fig:groups}).
They keep separate top groups until top-level jobs join them.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 groupbox/.style={draw=navy!75,dashed,rounded corners=6pt},
 source/.style={circle,draw=navy,fill=white,minimum size=6.6mm,inner sep=1pt},
 dest/.style={source,draw=teal,fill=teal,text=white},
 copybox/.style={draw=teal,fill=white,rounded corners=2pt,
                 minimum height=6.6mm,minimum width=17mm,inner sep=2pt},
 moveup/.style={-{Stealth[length=2mm]},thick,teal,shorten >=1pt,shorten <=1pt}]
\foreach \p/\offset in {0/0,1/8.05}{
 \begin{scope}[xshift=\offset cm]
  \fill[navy!6,rounded corners=8pt] (0,-.68) rectangle (6.12,2.14);
  \draw[groupbox] (.16,-.49) rectangle (5.96,.49);
  \draw[groupbox] (2.60,.97) rectangle (5.96,1.95);
  \node[anchor=east] at (-.05,0) {$j$};
  \node[anchor=east] at (-.05,1.46) {$j+1$};
  \node[source] (a1) at (.78,0) {$a_1$};
  \node[source] (a2) at (1.98,0) {$a_2$};
  \node[source] (a3) at (3.22,1.46) {$a_3$};
  \node[copybox] (lo) at (4.88,0) {$(i,j)$};
  \node[copybox] (hi) at (4.88,1.46) {$(i,j+1)$};
  \draw[teal,very thick] (lo) -- (hi);
  \ifnum\p=0\relax
   \node[font=\small\bfseries] at (2.67,3.56) {(a) Balance closure};
   \node at (2.67,2.78) {$\text{balance}\le 0,\quad s_C<8y_J$};
   \node[dest] (b1) at (.78,1.46) {$a_1$};
   \node[dest] (b2) at (1.98,1.46) {$a_2$};
  \else
   \node[font=\small\bfseries] at (2.67,3.56) {(b) Budget retirement};
   \node[anchor=east] at (-.05,2.78) {$J$};
   \node at (4.88,2.78) {$s_C\ge 8y_J$};
   \node[dest] (b1) at (.78,2.78) {$a_1$};
   \node[dest] (b2) at (1.98,2.78) {$a_2$};
   \node[dest] (b3) at (3.22,2.78) {$a_3$};
   \draw[moveup] (a3) -- (b3);
  \fi
  \draw[moveup] (a1) -- (b1);
  \draw[moveup] (a2) -- (b2);
 \end{scope}}
\end{tikzpicture}
\caption{The shared copies of machine $i$ link two per-level groups
(dashed) in one lower component $C$ (shaded). Arrows show the anchors'
final levels after the level-$j$ group closes. In (a), $a_1$ and $a_2$
advance without joining $a_3$'s group. In (b), the closure charge
triggers retirement, so all three anchors move to level $J$.}
\label{fig:groups}
\end{figure}

\paragraph{The complete rule.}
Set $K=10^5$ for diffuse conflicts and $\sigma=4(D_0+K+2)$.
A \emph{comparison} includes~\eqref{eq:mw}, assignment (private if
the anchor wins) and, below $J$, the balance test.
Only comparisons joining groups are \emph{merge jobs}.
The exception check counts even momentary visits but excludes
levels skipped on a jump to $J$.

\begin{algorithm}{One attempt at a fixed scale}\label{alg:attempt}
\small
\noindent\textbf{Preprocessing.} Construct the routes, anchors, lists and exceptional sets
(Lemmas~\ref{lem:private} and~\ref{lem:lists}). Abort on failure.
Start with singleton groups and lower components, inactive anchors,
and local lower copies with free diffuse slots. Set weights to one
and loads, counters, balances and budgets to zero.

\smallskip
\noindent\textbf{On a nonempty arrival of type $c$}
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=1.6em,topsep=2pt,itemsep=1.5pt]
\item If $c$ has a direct route, follow it and go to Step~4.
\item Let $a=a(c)$. If active, go to Step~3. Otherwise serve privately.
Upon reaching $10^5 y_0$ private work, activate $a$ at level~$0$ and add
$20y_0$ to its component budget. Go to Step~4.
\item At $a$'s level $j$, give priority to the first rule applicable
anywhere on $F_j(c)$. Use list order within that rule.
\begin{itemize}[leftmargin=1.4em,topsep=2pt,itemsep=1.5pt]
\item \emph{Tiny.} If some $c_i\le\tau$ on the list, send the job
directly to the first such $i$.
\item \emph{Diffuse.} For the first diffuse pair $(a,i)$, send directly to $i$ at
$j=J$. Below $J$, take the slot and send directly to $i$ if free,
or compare on $\{a\}$ if occupied.
\item \emph{Heavy.} Skip open shared copies in $a$'s group, or all machines
in that group if $j=J$. If none remain, compare on $F_j(c)\cup\{a\}$.
Otherwise contact the first remaining $i$. Below $J$ use
Table~\ref{tab:dispatch}. At $J$ merge the groups and compare on $\{a,i\}$.
\end{itemize}
\item If Step~3 triggers sharing, first charge $\mathrm{fwd}_j(a,i)$
if the two vertices were in the same lower component before the merge.
Mark $(i,j)$ ever-shared and link it to all ever-shared lower copies
of $i$. If any is retired, retire the incoming component. Otherwise
merge the linked components and close all ever-shared copies at
levels at most $h-2$, where $h$ is their highest level.

For every job, charge $20y_j$ once per level-$j$ balance closure and
retire any live component with $s_C\ge8y_J$. Abort if any $a'\in Z_\ell$
entered level $\ell$ while processing this job, or if any machine's
normalized load in this attempt exceeds $C_{\mathrm{stop}}\log\log m$.
\end{enumerate}
\end{algorithm}

\begin{table}[htb]
\centering
\begin{tabular}{@{}p{.215\linewidth}p{.745\linewidth}@{}}
\toprule
State of $(i,j)$ & Action on a lower-level heavy contact\\
\midrule
Retired & Serve privately and retire $a$'s component.\\[2pt]
Closed, live & Serve privately, merge only the lower components and
promote $a$ alone.\\[2pt]
Open, local & Record whether $a$ and $(i,j)$ are in the same lower
component. Merge groups and lower components. Serve locally and add
$c_i$ to $u_{i,j}$. Share in Step~4 if $\mathrm{fwd}_j(a,i)=0$
or the updated $u_{i,j}>1$.\\[2pt]
Open, shared & Merge the groups and lower components. Compare on
$\{a,i\}$.\\
\bottomrule
\end{tabular}
\caption{Lower-level heavy contacts in Step~3 of
Algorithm~\ref{alg:attempt}, in order of precedence. Only the last row
changes a weight.}
\label{tab:dispatch}
\end{table}

The same menu can arise in different ways. With a single nontiny
heavy option $i$ whose copy is open and shared, $\{a,i\}$ gives a merge job
if $i$ is outside the group and an internal job otherwise.
An empty list and a diffuse conflict both give $\{a\}$, but only
the former is internal. The conflict depends on an earlier proposal
that may have come from outside the group.

\section{Load and Promotion Bounds}\label{sec:proof}

We now prove Proposition~\ref{prop:attempt} assuming
Lemmas~\ref{lem:private} and~\ref{lem:lists}. Fix any prefix served by
Algorithm~\ref{alg:attempt}. To define $M$, count every main job
once, at the vertex selected by weighted greedy. A machine choice
contributes $c_i$ at $i$. An anchor choice, including a diffuse
conflict, contributes $b_c$ at $a(c)$. Let $M$ be the largest of
these vertex loads, summed across all levels. When the anchor wins,
we account for the physical work on its default route separately
using Lemma~\ref{lem:private}(iii).

Every physical machine $i$'s load comes from five sources:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Direct routes:} $O(1)$ per machine, except with probability
$O(m^{-20})$ (Lemma~\ref{lem:private}).
\item \emph{Local service and lower-level diffuse slots:} at most $2$
units of local work and at most $1$ accepted diffuse job per lower
level, contributing at most $3J=O(\log\log m)$ per machine
deterministically.
\item \emph{Private assignments at anchors:} each anchor incurs at most
$10^5 y_0+1$ private work through activation, at most $1$ direct private
job per lower level on contacting a closed copy, at most $1$ direct
private job on contacting a retired copy, and at most $M$ private work
from weighted greedy, totaling at most
$10^5 y_0+J+2+M=O(\log\log m+M)$ private work per anchor. By
Lemma~\ref{lem:private}(iii), all private assignments add at most
$O(\log\log m+M)$ load to any physical machine.
\item \emph{Main greedy load on physical machines:} at most $M$ per
machine.
\item \emph{Cross-component tiny work and top-level diffuse work:} these jobs can reach $i$ without joining the groups that use $i$
for comparisons. We must sum their contributions across components.
\end{enumerate}
On the event that direct routes incur $O(1)$ load, every physical
machine $i$ therefore has total load at most
\begin{equation}\label{eq:load-reduction}
\begin{aligned}
 O(\log\log m+M)
 &+ (\text{tiny work on }i\text{ across all levels}) \\
 &+ (\text{top-level diffuse work on }i).
\end{aligned}
\end{equation}

At lower levels the balance test controls $M$ once we bound the
number of interacting weights. We first relate these interactions
to the component budgets, then bound the probability of accumulating
a large budget by identifying the arrivals that paid for it.
The same argument controls traffic from different components to a
single machine. At the top, where there is no balance test, we use
the resulting cover by tested blocks to schedule internal jobs
over a small number of time intervals.

\subsection{Group Closures and Carrying Weights Across Levels}\label{sec:certify}

Fix a lower-level group at level $j$ at the end of a prefix, and
include all main jobs inherited through mergers. Its participants are
the vertices that appeared on at least one of these menus, whether or
not greedy chose them. For each participant $v$, let
$w_v^{\mathrm{first}}$ and $w_v^{\mathrm{last}}$ be its weights just
before its first and just after its last comparison at level $j$,
respectively. Set
\[
       A=\sum_v w_v^{\mathrm{first}},\qquad
       W=\sum_v w_v^{\mathrm{last}} .
\]
The times of the last comparisons may differ. For example, an anchor
that advanced alone may have received further updates at a higher
level. Those later updates do not enter $W$.

By Section~\ref{sec:dispatch}, every coordinate of a lower-parity
weight vector appears on menus in nondecreasing order of level.
Thus no update to the same coordinate at another level intervenes
between the first and last comparisons here. Since groups only merge,
all intervening comparisons at level $j$ are included as well. It
follows that $W=A+\sum\Delta w$ and the group's balance is
$A-\sum\Delta w=2A-W$. Immediately after a main comparison we have
$A>0$, and the balance test closes the group precisely when $W\ge2A$.

Consider a group with at least one main job. Regard the
$w_v^{\mathrm{last}}/W$ as prices of total mass one. Each job was
assigned to its cheapest option at the weights current at its arrival,
and all of these weights are at most their respective last values.
Fix any offline schedule of makespan at most $D$ on the actual menus $H_r$,
writing $r\to v$ if it assigns job $r$ to vertex $v$ at option cost
$c_{rv}$. With $w_v^{(r)}$ denoting $v$'s weight just before job $r$,
summing the updates~\eqref{eq:mw} gives
\begin{equation}\label{eq:mw-cmp}
 \sigma(W-A)
 =\sum_r\min_{v\in H_r} c_{rv} w_v^{(r)}
 \le\sum_v w_v^{\mathrm{last}}\sum_{r\to v} c_{rv}
 \le DW .
\end{equation}
The exact same argument holds on any fixed vertex set over an interval
in which every update touching the set has its entire menu inside it,
taking $A$ and $W$ to be the initial and final weight sums on the set.
For $D\le D_0+K+2$, our step size $\sigma=4(D_0+K+2)$ (with
diffuse-conflict allowance $K=10^5$) yields $W\le4A/3$, whereas a
balance closure requires $W\ge2A$ with $A>0$. Combining this gap with
the forest structure of merge jobs determines what every closure
certifies.

\begin{lemma}[Balance closures]\label{lem:closing}
Whenever a lower-level group closes by the balance test, either its
internal jobs have full-menu optimum strictly greater than $D_0$, or
some member anchor has incurred more than $K$ diffuse conflicts at this
level. Moreover, if the group contains fewer than $k$ machine copies,
every internal job in the group has a short backup list.
\end{lemma}
\begin{proof}
Merge jobs join previously distinct groups, so their pairs form a forest
even when local service causes extra mergers. Orienting each tree away
from its root schedules all merge jobs at load at most $1$ per vertex.
Each diffuse conflict uses a singleton private menu of cost at most $1$.
If neither alternative held, combining these with a full-menu internal
schedule of load $D_0$ would give load at most $D_0+1+K$ on the actual
menus, contradicting~\eqref{eq:mw-cmp}. Finally, every machine listed by
an internal job lies in the group, forcing its list length below $k$.
\end{proof}

The same balance test controls the total load accumulated over all
levels of one parity. The key is to fix the menus produced by the
online run. We can reorder the weight updates on those menus for the
analysis, even though changing the arrival order could change the
menus themselves.

\begin{lemma}[Carrying weights]\label{lem:carry}
Fix one of the two lower-level weight vectors, viewing each anchor and
physical machine as one coordinate across all levels of that parity.
Suppose $V$ is a set of $q\ge1$ coordinates such that, at every level of
this parity, $V$ contains either all or none of the participants
(vertices appearing on a main menu) of each final group, and every
lower-level group touching $V$ uses the balance test. Then every
coordinate in $V$ incurs total main load at most
\begin{equation}\label{eq:parity-load}
 2\sigma(\log q+J\log 3).
\end{equation}
\end{lemma}
\begin{proof}
Immediately before any main update in a lower-level group (after
crediting newly appearing vertices), the group is open and satisfies
$W<2A$. Since one update~\eqref{eq:mw} multiplies total weight by at
most $1+1/\sigma$, even a closing update leaves $W\le3A$.

Keep the realized menus fixed and reorder all main comparisons of
this parity by level, preserving relative order within each level. By
Section~\ref{sec:dispatch}, the sequence of comparisons touching any
coordinate is unchanged, so by induction every comparison sees the same
weights and makes the same update as in the actual run.

At each level of this parity, summing $W\le3A$ over all final groups
whose participants lie in $V$ (their participant sets are pairwise
disjoint, and other coordinates in $V$ keep unchanged weights) shows
that the weight sum on $V$ multiplies by at most $3$ per level. Starting
from unit weights gives $\sum_{v\in V}w_v^{\mathrm{final}}\le q3^J$.
Since $\log(1+c/\sigma)\ge c/(2\sigma)$ for $c\in(0,1]$, every
coordinate in $V$ incurs main load at most
$2\sigma\log(q3^J)=2\sigma(\log q+J\log 3)$.
\end{proof}

\subsection{Component Trees and Tested-Block Covers}\label{sec:roots}

We use two trees on the same lower component. A \emph{search tree}
shows that preprocessing can find its anchors. A \emph{probability
tree} identifies arrivals witnessing the connections. The difference
matters when a local copy $(i,j)$ shares at positive charge. The
search tree can spend the charge on the edge from the caller to $i$.
The probability tree must leave that arrival for the estimate of
sharing charges. Since local work has just exceeded one, it can
reach the copy via the first contact instead.

Record a link for each heavy contact within a live component, and
identify ever-shared copies of a machine at zero cost in both
directions. Table~\ref{tab:trees} gives the costs before the search
graph's $\log\log m$ edge fees. A forward step in the probability
tree is free because we count the at most $k$ targets of an uncharged
arrival directly.

\begin{table}[htb]
\centering\small
\begin{tabular}{@{}llcc@{}}
\toprule
Tree & Available contacts & Anchor to copy & Copy to anchor\\
\midrule
Search & All & $\mathrm{fwd}_j(a,i)$ & $y_j$\\
Probability & All except charged services & $0$ & $y_j$\\
\bottomrule
\end{tabular}
\caption{Link costs for the two directed trees on a live lower
component. The same component budget $s_C$ bounds both trees.}
\label{tab:trees}
\end{table}

Fix either row of Table~\ref{tab:trees}. For any vertex $v$ of a live
lower component $C$, let $T_C(v)$ be the minimum cost of a directed
outward tree rooted at $v$ reaching every anchor and every ever-shared
copy of $C$ (unshared copies need not be reached, since reaching every
single-job machine would overcharge an anchor).

A bound on the cost of a tree from one particular root would not
suffice. A later contact may enter $C$ through any of its vertices.
Moreover, a contact with a closed, unretired copy promotes the
caller without a new budget charge. To allow for both possibilities
we reserve a \emph{root credit} $\mathrm{cr}(v)$ when using $v$ as the root.
\[
\begin{array}{c|c|c|c|c}
 v & \substack{\text{inactive anchor or}\\\text{untouched copy}}
   & \text{active anchor at }j
   & \text{touched open copy at }j & \text{closed copy at }j\\ \hline
 \mathrm{cr}(v)&0&8y_j&6y_j&17y_j
\end{array}
\]
For example, a newly touched copy can reach its caller at cost $y_j$,
leaving $7y_j$ of the caller's $8y_j$ credit, enough for the copy's
$6y_j$. Conversely, a caller entering through a closed copy can spend
at most $y_j/100$ to reach it and still retain $16y_j=8y_{j+1}$ of
its $17y_j$ credit, enough to advance a level.

The bound below is required separately for every root. Thus when a
group closes, the budget needs to cover only the largest increase
in credit for a single root. This is at most $11y_j$ for a copy and
$8y_j$ for an anchor, both covered by the one charge of $20y_j$.
For an individual copy closed by sharing at level $h\ge j+2$, we can
start for free from the higher copy with credit at least
$6y_h\ge24y_j$. At $h=j+1$ this would guarantee only $12y_j$, too
little for closure. Appendix~\ref{app:credits} proves the invariant
over all updates.

\begin{lemma}[Root credits]\label{lem:credits}
For either tree and every vertex $v$ of a live lower component $C$,
\begin{equation}\label{eq:root-credit}
 T_C(v)+\mathrm{cr}(v)\le s_C .
\end{equation}
This bound continues to hold after the final action triggering budget
retirement (immediately before the forced transfer to level~$J$), and
for retirement by attachment it holds on the incoming piece immediately
before attachment.
\end{lemma}

\paragraph{A single tested block before retirement.}
An ordinary promotion to $J$ gives the promoted anchor credit $8y_J$,
so~\eqref{eq:root-credit} forces retirement. Before a job is processed,
each live component has budget below $8y_J$. A job can bring together
at most three live components, those containing the caller, the
selected copy, and the previously ever-shared copies of that machine.
The job adds at most $20y_j\le10y_J$, so the budget just before
freezing is at most $34y_J$.

Suppose $C$ has $t\ge1$ active anchors. Root a search tree at any one
of them, project copies onto physical machine labels, take an outward
spanning tree and prune machine leaves. Every remaining machine has
at least one anchor child, so there are at most $t-1$ machines and
$2t-2$ edges. The edge fees sum to at most
$2t\log\log m\le20ty_0\le s_C$ by the activation charges. Including
the costs in Lemma~\ref{lem:credits}, the search costs at most
$2s_C\le68y_J<256y_J$. This works from every anchor. The anchor set
of $C$ is therefore a tested block, as is the anchor set of any group
closing inside it by the subset property of
Definition~\ref{def:tested-block}.

\paragraph{What can still connect after retirement?}
Ignore inactive singletons. A \emph{piece} is a live lower
component or a retired one as it stood just before freezing, with
budget at most $34y_J$. Join pieces at each attachment to a retired
copy, whether by contact or by sharing. Add the top machine vertices
and the edges of top-level merge jobs. Each connected component of
this graph is a \emph{combined component}, of \emph{weight} $s$ equal
to the sum of its piece budgets.

Every lower machine copy used in a comparison is ever-shared.
All ever-shared copies of a machine lie in one combined component,
so its lower weight coordinates are isolated as required in
Lemma~\ref{lem:carry}. A combined component may outgrow a single
tested block. Appendix~\ref{app:frozen} covers its top anchors by
cutting a tree of pieces into subtrees of weight $O(y_J)$.

\begin{lemma}\label{lem:frozen}
Suppose an anchor has reached level $r$ or higher (counting direct
transfer to $J$ as reaching all intervening levels). Then its combined
component has weight $s\ge8y_r$, and:
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a directed outward tree on anchors and physical machine labels,
rooted at this anchor and spanning all anchors of the component, with
total machine-to-anchor cost $R_{\mathrm{rev}}\le2s$, using a distinct
uncharged heavy contact (at its contact level) for each edge.
\item The component's top-level anchors can be covered by $O(1+s/y_J)$
tested blocks consisting solely of top-level anchors.
\end{enumerate}
\end{lemma}

\subsection{Decoupling Arrivals and Local Witnesses}\label{sec:histories}

Lemma~\ref{lem:lists} applies to a fixed set of anchors. Conditioning
on the group that actually closes would bias its job counts. Indeed,
the closure itself is evidence of overload or repeated conflicts
(Lemma~\ref{lem:closing}), and early closures affect which anchors
can meet later.

We separate potential contacts from the internal jobs and conflicts
that certify a closure. Given activations and candidate contacts,
it suffices to record \emph{when} each group closes relative to
these events and \emph{who} triggers the closure. For each possible
record we can recover the closing groups, test them on the unexposed
arrivals, and sum the resulting bounds over records.

\paragraph{Independent candidate streams.}
For each anchored type $c$ generate independent Poisson streams
of rate $\lambda_c$ on $[0,1]$, independently across types. Use one
for initial private service through activation, one per level for
internal jobs, and separate streams for tiny assignments, successful
lower diffuse proposals and top diffuse proposals. Split heavy contacts
between $\RR$ for charged services and $\SSS$ for all other contacts,
including top merges. This keeps the arrivals used to locate a
machine separate from those used to bound its sharing charge.

At each \emph{raw} point, consult the state just before the point.
Accept it only if its stream matches the action prescribed for $c$.
Unless $c$ would cause a diffuse conflict, exactly one stream
can supply it, at rate $\lambda_c$. The raw streams are independent
even though acceptance depends on the entire history.

An outside anchor can occupy a diffuse slot, so the actual conflicts
at $a$ depend on arrivals elsewhere. For $j<J$, let $u_{ai}^{(j)}$
be the rate of types at $a$ whose list has no tiny entry and whose
first diffuse option is $i$. Each type contributes to at most one
such rate at level $j$, and $u_{ai}^{(j)}\le 2^{-y_j}$. While $a$
is at level $j$, its conflict rate is
\[
 R_{aj}=\sum_{i:\,(i,j)\text{ has an occupied diffuse slot}}u_{ai}^{(j)} .
\]
Set $R_{aj}=0$ otherwise. To bound conflicts without inspecting outside
arrivals, give each lower pair $(a,j)$ an independent Poisson clock
of rate $\rho_j=2^{-\lfloor y_j/5\rfloor}$. When $0<R_{aj}\le\rho_j$,
accept a tick with probability $R_{aj}/\rho_j$ and choose a conflicting
type in proportion to its rate. Each such type then arrives at rate
$\rho_j(R_{aj}/\rho_j)(\lambda_c/R_{aj})=\lambda_c$. Otherwise reject
the tick. The raw tick count bounds all accepted conflicts at $(a,j)$
and can be sampled before we know who occupies any slot.

Up to the first excess $R_{aj}>\rho_j$, the accepted input has
the original Poisson law (Appendix~\ref{sec:split}). This
\emph{auxiliary process} suppresses conflicts during an excess,
omits the physical load guard and continues past exceptional visits,
disabling the balance test in any lower group meeting $Z_j$.
Section~\ref{sec:topsection} proves agreement with
Algorithm~\ref{alg:attempt} with probability $1-o(1)$.

\paragraph{From a component to a local event.}
Fix an anchor $a_0$, a level $0\le r\le J$, a weight threshold
$s_0\ge0$, and a set $U\ni a_0$ of $1\le t\le\log^3 m$ anchors.
Let $B_U$ be the event that each anchor in $U$ has at most $\log^2 m$
raw points in each of $\SSS$ and $\RR$ over $[0,1]$. Write
$E_U=E_U(a_0,r,s_0)$ for the event that $B_U$ holds and at some prefix
a combined component has active anchor set \emph{exactly} $U$ and
weight at least $s_0$, with $a_0$ having reached at least level $r$. As in
Lemma~\ref{lem:frozen}, we count a transfer to $J$ as reaching every
intervening level. This convention only enlarges the event we bound.

An outside contact could enlarge this component, so the streams
on $U$ alone need not determine $E_U$. We seek an event $W_U$
on these streams that contains $E_U$. Decay in $t$ will rule out
large groups, decay in $y_r$ will offset the offered-work cap at
level $r$, and decay in $s_0$ will bound component weights and hence
the number of tested blocks needed at the top.

\begin{lemma}[Local witnesses]\label{lem:witness}
For every $a_0,r,s_0$, and $U$ as above, there is an event
$W_U=W_U(a_0,r,s_0)\supseteq E_U$ depending solely on the initial
private, heavy-contact, lower internal, and conflict-clock streams on
$U$, such that
\begin{equation}\label{eq:witness}
 \sum_{\substack{U\ni a_0\\ |U|=t}}\Pr(W_U)
 \le(\log m)^{-40t}\exp(-8y_r-2s_0).
\end{equation}
In particular, local witnesses on disjoint fixed anchor sets are
independent.
\end{lemma}

For fixed disjoint sets $U_i$ with specified roots and thresholds,
$\Pr(\bigcap_i E_{U_i})\le\prod_i\Pr(W_{U_i})$. The tiny and diffuse
proposal streams also remain independent of the witnesses. We use
both facts to bound traffic from many components to one machine.

To construct $W_U$, fix a prefix witnessing $E_U$. The component's
weight comes from activations, balance closures and charged services.
Let $P$ be the sum of $y_j$ over its balance closures, counting each
group once, and let $D$ be the total positive sharing charge. Then
$s=20ty_0+20P+D$. Lemma~\ref{lem:frozen} gives a tree rooted at
$a_0$ with reverse cost $R_{\mathrm{rev}}\le2s$. Since $s\ge8y_r$
and $s\ge s_0$, we have
\begin{equation}\label{eq:pay}
 R_{\mathrm{rev}}+8y_r+2s_0\le 5s=100ty_0+100P+5D .
\end{equation}
The initial private streams tell us which anchors activate.
The raw $\SSS$ points supply the tree edges and, together with
$\RR$, will give an upper bound on $D$. This leaves $P$. To recover
it and test the closures, we need just the anchor set and level of
each group that closes by the balance test.

\paragraph{Replaying closures.}
Expose only the initial private and raw $\SSS,\RR$ streams on $U$,
denoting this information by $\mathcal G_U$. Order activations and
all raw heavy points, including rejected ones, on a chronological
grid. Gap $q$ follows point $q$ and runs to the next point, or to
time~$1$ for the last gap.

A description $\xi$ lists records $(q,a)$ in order. Each forces
the current lower group of $a$ to close in gap $q$
(Figure~\ref{fig:replay}). A closure triggered by point $q$ itself
comes first in that gap. In the actual run we record the caller,
who is still at the closing level. An arbitrary group member might
already have advanced alone, in which case its current level would
identify the wrong group.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 stage/.style={anchor=west,inner sep=0pt,font=\small\bfseries},
 point/.style={circle,fill=navy,text=white,minimum size=5mm,
               inner sep=0pt,font=\footnotesize},
 event/.style={font=\footnotesize,align=center,inner sep=1pt},
 test/.style={fill=navy!5,draw=navy!50,rounded corners=3pt}]
 \node[stage] at (0,3.10) {Grid on $U$};
 \node[stage] at (0,2.05) {Replay $\xi$};
 \node[stage] at (0,.50) {Test $H_\xi$};
 \fill[teal!10,rounded corners=3pt] (9.60,2.72) rectangle (12.50,3.43);
 \draw[navy] (2.80,3.10) -- (15.20,3.10);
 \foreach \x/\t in {2.80/0,15.20/1}{
  \draw[navy] (\x,2.98) -- (\x,3.22);
  \node[event] at (\x,3.58) {$\t$};}
 \foreach \x/\n in {3.90/1,5.90/2,7.85/3,9.60/4,12.50/5,14.20/6}
  \node[point] at (\x,3.10) {\n};
 \node[event] at (3.90,3.82) {Activate\\$a$};
 \node[event] at (5.90,3.82) {Activate\\$b$};
 \node[event] at (7.85,3.82) {Raw $\SSS$\\at $a$};
 \node[event] at (9.60,3.82) {Raw $\SSS$\\at $b$};
 \node[event,text=teal] at (11.05,3.72) {Gap 4};
 \node[event] at (12.50,3.82) {Raw $\RR$\\at $a$};
 \node[event] at (14.20,3.82) {Raw $\SSS$\\at $b$};
 \node at (6.15,2.05) {$a$ and $b$ join the same level-$0$ group};
 \draw[thick,teal] (11.05,3.10) -- (11.05,2.05);
 \node[fill=teal,text=white,rounded corners=3pt,inner sep=4pt]
  (record) at (11.05,2.05) {$(4,a)$};
 \draw[-{Stealth[length=2mm]},thick,teal] (record) -- (12.35,2.05);
 \node[anchor=west,inner sep=0pt] at (12.50,2.05) {Close the group};
 \foreach \y in {0,1}
  \draw[test] (2.80,{\y-.31}) rectangle (15.20,{\y+.31});
 \node at (9,1) {$\OPT_{\mathrm{short}}>D_0$ for the group's raw internal short jobs on $[0,1]$};
 \node[font=\footnotesize\itshape,inner sep=0pt] at (9,.50) {or};
 \node at (9,0) {At least one level-$0$ conflict clock in the group ticks $K$ or more times on $[0,1]$};
\end{tikzpicture}
\caption{A hypothetical closure on $U=\{a,b\}$. Suppose points $3$
and $4$ select the same copy. The record $(4,a)$ closes the resulting
group and promotes both anchors. If this is the only record,
replay stops here. Point $5$ still counts toward the raw $\RR$
bound and may contribute to $D^+$ below. Only $\SSS$ points can
supply tree edges. The two tests use unexposed streams.}
\label{fig:replay}
\end{figure}

The replay tracks lower groups and components, copy flags, local
work, anchor levels and budgets. These suffice to decide whether to
accept each raw heavy point at an active lower anchor. Skip points
at inactive and top anchors. Internal jobs and conflicts affect this
state only through the recorded closures, so we need no weights,
balances, comparison outcomes or diffuse slot occupancies.

Process each gap's records in order, charging for each closure and
promoting the members still at that level. Attachments to retired
copies take effect immediately. Settle budget retirements at the
end of the gap. For the actual description this delay preserves
every recorded closure. Through the witnessing prefix no further
lower merger involving $U$ occurs in the gap, and a component that
retires has no later closure there.

Stop after the last record. The empty description needs no replay.
In particular, we need not recover the witnessing prefix or verify
that its component actually formed. We will look for the tree and
bound the charges separately using raw points on all of $[0,1]$.

Why can we ignore contacts from outside $U$? Through the witnessing
prefix, a link to an outside anchor would persist, contradicting the
requirement that the component have \emph{exactly} the anchors in $U$.
Suppose a lower scan from $U$ reaches a copy held outside $U$.
The actual run sees an outside copy and replay
sees an untouched one. Neither skips it, and both reject an $\RR$
point since the contact would be uncharged. An accepted $\SSS$ point
would create the forbidden link.
The same exclusion applies to links formed by sharing. An outsider
can occupy a diffuse slot, but the records already capture the
resulting closures. Thus replay recovers the actual closing groups
on $E_U$ (Claim~\ref{clm:replay}).

A description is \emph{valid} if replay is well defined, no anchor
belongs to two groups closing at the same level, and each decoded
closing anchor set $B$ at level $j$ is a tested block disjoint from
$Z_j$. Denote the decoded pairs by $(B,j)\in\xi$ and write
$P(\xi)=\sum_{(B,j)\in\xi}y_j$. For each pair, let $H_{B,j}$ be
the event that over $[0,1]$ the raw internal short jobs of $B$
at level $j$ have full-menu optimum above $D_0$ or some member's
level-$j$ conflict clock ticks at least $K$ times. Write $H_\xi$
for the intersection of these events.

On $E_U$ the actual description is valid by Section~\ref{sec:roots}
and the rule disabling balance closures in groups meeting $Z_j$.
It has $P(\xi)=P$. Every machine copy in a closing group was first
touched by an $\SSS$ point. Under $B_U$ there are thus at most
$t\log^2 m<k$ such copies, so every internal job is short. If
$H_{B,j}$ failed, deleting unused jobs from the raw schedule would
give load at most $D_0$ for the actual internal jobs, with fewer
than $K$ conflicts per anchor. This contradicts
Lemma~\ref{lem:closing}. Thus the actual description passes $H_\xi$.

For a \emph{fixed} valid $\xi$, $\mathcal G_U$ determines the pairs
$(B,j)$ and leaves their test streams unexposed. Closing groups at
one level have disjoint anchor sets, and different levels use
independent streams. Hence
\[
 \Pr(H_\xi\mid\mathcal G_U)
   =\prod_{(B,j)\in\xi}\Pr(H_{B,j}\mid\mathcal G_U).
\]
Different descriptions may test the same jobs. We take a union
bound over descriptions without conditioning on which one occurred.

\paragraph{The witness and its probability.}
To bound the sharing charge $D$ without identifying the charged arrivals,
let $M_U$ contain every machine listed at any level by a raw
$\SSS$ point on $U$. For each raw $\RR$ point of type $c$ at
$a\in U$, take the largest $\mathrm{fwd}_j(a,i)$ over heavy pairs
with $j<J$, $i\in M_U\cap F_j(c)$ and $c_i>\tau$, or zero if
none exists. Call this maximum $z(c)$ and let $D^+$ be the sum of
$z(c)$ over the raw $\RR$ points on $U$. Every charged service
targets a copy first touched by an earlier $\SSS$ point, so
$D^+\ge D$ on $E_U$.

Let $\mathcal F_{\SSS}(U,a_0)$ consist of the outward trees rooted
at $a_0$ with anchor set exactly $U$ and no machine leaves. Each
edge between $a$ and $i$ specifies a level $j$ at which the pair is
heavy and a distinct raw $\SSS$ point of type $c$ at $a$ with
$i\in F_j(c)$ and $c_i>\tau$. For $U=\{a_0\}$ we allow the empty tree.

Write $A_U$ for the event that all anchors in $U$ activate.
Define $W_U$ to require $A_U$, $B_U$, and the existence of a valid
description $\xi$ passing $H_\xi$ and a tree
$\mathcal T\in\mathcal F_{\SSS}(U,a_0)$ such that
\[
 R_{\mathrm{rev}}(\mathcal T)+8y_r+2s_0
 \le 100ty_0+100P(\xi)+5D^+ .
\]
On $E_U$ the actual description and the tree of
Lemma~\ref{lem:frozen}(i) satisfy this inequality by~\eqref{eq:pay}.
Hence $E_U\subseteq W_U$.

Give each candidate pair weight equal to the exponential of the
right side minus the left. On $W_U$ at least one pair passing
$H_\xi$ has weight at least one. Summing over all pairs gives
\begin{equation}\label{eq:witness-sum}
\begin{aligned}
 \ind_{W_U}
 &\le \ee^{100ty_0-8y_r-2s_0}\ind_{B_U}\ind_{A_U}\\
 &\quad{}\times
 \left(\sum_{\mathcal T\in\mathcal F_{\SSS}(U,a_0)}
                 \ee^{-R_{\mathrm{rev}}(\mathcal T)}\right)
 \ee^{5D^+}
 \left(\sum_{\xi\ \mathrm{valid}}\ee^{100P(\xi)}\ind_{H_\xi}\right).
\end{aligned}
\end{equation}
The two sums multiply because we allow every tree to pair with
every description, even if they could never occur in the same run.
This step uses no independence between trees and descriptions.

\begin{proof}[Proof of Lemma~\ref{lem:witness}]
All quantities defining $W_U$ depend solely on the initial private,
heavy-contact, lower internal, and conflict-clock streams on $U$, and
Claims~\ref{clm:replay}--\ref{clm:trees} in Appendix~\ref{sec:split}
confirm that $E_U\subseteq W_U$. We take expectations
in~\eqref{eq:witness-sum} in three stages, using the bounds proved in
Appendix~\ref{sec:split}.

First condition on $\mathcal G_U$. By~\eqref{eq:pressure} and the
conflict-clock tail, a single test has probability at most
$\exp(10|B|-9000y_j)$, which absorbs both $\ee^{100P(\xi)}$ and the
polylogarithmically many choices per record under $B_U$; since
$\sum_{(B,j)\in\xi}|B|\le Jt$, Claim~\ref{clm:replay} bounds the
conditional expectation of the description sum by $2\ee^{10Jt}$
via~\eqref{eq:desc}.

Next drop the $\RR$ count restriction. Conditional on $\SSS$, the
remaining count bound keeps $|M_U|$ polylogarithmic; for each positive
charge $d$, the factor $2^{-200d}$ in~\eqref{eq:fwd-rate} absorbs
$\ee^{5d}$ while $(\log m)^{-100}$ pays for the choices of anchor,
level, and target, so Claim~\ref{clm:sharing-mgf} gives
$\E[\ee^{5D^+}\mid\SSS]\le\ee$ via~\eqref{eq:extra-mgf}.

Finally drop the $\SSS$ count restriction. The activation event $A_U$
is independent of $\SSS$ and factors across anchors: each anchor
activates only if its Poisson sum of potential private work (mean at
most $1000$ and jumps at most $1$ by Appendix~\ref{sec:private})
reaches $10^5 y_0$, so exponential Markov gives
\[
 \Pr(A_U)\le\exp\!\bigl(t(1000(\ee-1)-10^5 y_0)\bigr)\le\ee^{-90000ty_0}.
\]
In the tree sum, distinct raw points allow edge rates to multiply via
the Poisson counting identity: a forward step contributes $O(k\log m)$
at a fixed level, and a reverse step contributes at most
$\ee^{-y_j}\sum_a\lambda_{ai}^{(j)}\le\tau^{-1}$. Summing over shapes,
levels, and anchor sets $U\ni a_0$ of size $t$, Claim~\ref{clm:trees}
bounds the expected tree sum by $(\log m)^{150t}$
via~\eqref{eq:tree-sum}. Combining the three bounds yields
\begin{align*}
 \sum_{\substack{U\ni a_0\\ |U|=t}}\Pr(W_U)
 &\le \ee^{-8y_r-2s_0}\,2\ee(\log m)^{150t}
      \exp\!\bigl(10Jt-(90000-100)ty_0\bigr) \\
 &\le (\log m)^{-40t}\exp(-8y_r-2s_0). \qedhere
\end{align*}
\end{proof}

\subsection{Component Sizes, Top Load, and Final Bound}\label{sec:topsection}

We first use Lemma~\ref{lem:witness} to bound component sizes, promotion
probabilities, and lower-level main load. Let
$\mathcal{E}_{\mathrm{good}}$ be the good event that every anchor has at
most $\log^2 m$ raw points in each of its uncharged-heavy and
charged-service streams and that every prefix combined component has at
most $\log^2 m$ anchors and weight at most $50\log m$. Since each anchor
has arrival rate $O(\log m)$ by~\eqref{eq:anchor}, the Poisson tail
$\Pr(\Poi(\mu)\ge n)\le(\ee\mu/n)^n$ ($n\ge\mu$) and a union bound over
all $O(m\log m)$ anchors give failure probability $m^{-\omega(1)}$ for
the raw counts. At the first step any combined component exceeds
$\log^2 m$ anchors, at most three components merge, so its size lies in
$(\log^2 m,\log^3 m]$. Summing~\eqref{eq:witness} over all $O(m\log m)$
roots and crossing sizes $\log^2 m<t\le\log^3 m$ ($r=s_0=0$), and over
$t\le\log^2 m$ at $s_0=50\log m$, yields
\begin{equation}\label{eq:G}
\begin{aligned}
 \Pr(\mathcal{E}_{\mathrm{good}}^c) &= O(m^{-20}), \\
 \Pr(\mathcal{E}_{\mathrm{good}},\ a\text{ reaches at least level }j)
 &\le \ee^{-8y_j} \quad \text{for every fixed }a,j,
\end{aligned}
\end{equation}
where the second bound sums~\eqref{eq:witness} over $1\le t\le\log^2 m$
at $s_0=0$. By Lemma~\ref{lem:lists}(i) ($|Z_j|\le\ee^{y_j}$) and a
union bound over $j$ and $a\in Z_j$, the probability of any exceptional
visit is at most
\[
 \Pr(\mathcal{E}_{\mathrm{good}}^c)+\sum_{j=0}^{J}|Z_j|\ee^{-8y_j}
 \le \Pr(\mathcal{E}_{\mathrm{good}}^c)+\sum_{j=0}^{J}\ee^{-7y_j}
 = o(1).
\]

On $\mathcal{E}_{\mathrm{good}}$, every combined component with $t$
anchors has $20ty_0\le s\le50\log m$, so $t=O(\log m/\log\log m)$.
Because each machine copy's first contact uses an uncharged heavy
contact, the component touches at most $t\log^2 m$ copies, so each
lower-parity weight vector has at most
$q\le t+t\log^2 m=\mathrm{poly}(\log m)$ participating coordinates.
Without exceptional visits, every lower-level group with a main
comparison uses the balance test, so Lemma~\ref{lem:carry} immediately
bounds lower-level main load by $O(\log\log m)$.

It remains to bound cross-component tiny and top-level diffuse work,
rule out diffuse-conflict suppression, and bound top-level main load
(where groups never close).

\begin{lemma}\label{lem:remaining}
Except on an event of probability $o(1)$, the following hold on
$\mathcal{E}_{\mathrm{good}}$ without exceptional visits:
\begin{enumerate}[label=\textup{(\roman*)},beginpenalty=10000]
\item Every machine receives at most $40$ units of tiny work per level
and at most $50(\log m)/y_J$ units of top-level diffuse work, and no
diffuse conflict requires suppression.
\item In every combined component with $q$ top-level vertices, the final
sum of their top-level weights is at most
$q(4/3)^{\lceil\log\log m\rceil}$.
\end{enumerate}
\end{lemma}

The marginal bound~\eqref{eq:G} alone cannot handle correlations across
different components. To prove part~(i) (Appendix~\ref{sec:outside}), we
expand the exponential moment of incoming work across final combined
components, replacing component events by the independent local
witnesses of Lemma~\ref{lem:witness} to pay $\ee^{-8y_j}$ per
contributing component (offsetting the $\ee^{y_j}$ offered-work cap),
while using small tiny sizes or low diffuse rates within each component.

For part~(ii), the absence of a balance test at level $J$ helps us.
At a lower level, internal jobs can cause closures and thus change the
groups formed later. At the top, we can expose the final components
before seeing the raw internal streams. Even then a direct union bound
on a single overload per component would be too weak, since
$y_J=o(\log m)$. Instead, cut each component's stream whenever the
jobs since the previous cut first require makespan greater than $D_0$.
We can afford $\lceil\log\log m\rceil$ intervals in the weight
argument. For a cover by $b=O((\log\log m)^{1/4})$ blocks, the
exponent we obtain for this many cuts is of order
$y_J\log\log m/\log(2b)=\omega(\log m)$, enough for a union bound.

\begin{proof}[Proof of Lemma~\ref{lem:remaining}\textup{(ii)}]
Expose all streams and conflict-clock marks except the raw candidate
top-level internal streams. At level $J$, every merge precedes the
greedy comparison, and neither top weights nor private-cycle positions
affect future mergers, promotions, or retirements. Because the auxiliary
process drops the physical load guard, this fixes all final combined
components, $\mathcal{E}_{\mathrm{good}}$, and all exceptional visits,
while the raw candidate top-level internal streams keep their
independent Poisson laws. Assume $\mathcal{E}_{\mathrm{good}}$ holds
and there are no exceptional visits.

Fix a combined component with $t\ge1$ top-level anchors, so
$t=O(\log m/\log\log m)$. Every machine on a top-level main menu enters
through a top merge (an uncharged heavy contact), so at most
$t\log^2 m<k$ machines appear; hence every actual top-level internal job
is short, and every top-level main menu touching the component lies
inside it.

Pool the raw top-level internal streams of short types at these $t$
anchors over $[0,1]$ (including arrivals before they reached level $J$).
Cut this stream immediately after the first job pushing the full-menu
optimum above $D_0$, and repeat on the remaining suffix. By
Lemma~\ref{lem:frozen}(ii), the $t$ top-level anchors are covered by
$b=O(1+(\log m)/y_J)=O((\log\log m)^{1/4})$ tested blocks consisting
solely of top-level anchors, hence disjoint from $Z_J$ because no
exceptional visit occurs. By~\eqref{eq:pressure}, the probability of a
cut in a fresh unit interval is at most
\[
 p_{\mathrm{cut}}:=\exp\!\left(10t-\frac{10^5 y_J}{\log(2b)}\right).
\]
Each cut is a stopping time; by the strong Markov property, the
remaining suffix is a fresh Poisson sample of duration at most $1$, so
deletion monotonicity bounds the conditional probability of another cut
by $p_{\mathrm{cut}}$. Since $y_J=\Theta(\log m/(\log\log m)^{1/4})$ and
$b=O((\log\log m)^{1/4})$, we have $t\lceil\log\log m\rceil=O(\log m)$
and
\[
 \frac{y_J\lceil\log\log m\rceil}{\log(2b)}
 =\Omega\!\left(
   \frac{(\log m)(\log\log m)^{3/4}}{\log\log\log m}
  \right)
 =\omega(\log m),
\]
so at least $\lceil\log\log m\rceil$ cuts occur with probability at most
$p_{\mathrm{cut}}^{\lceil\log\log m\rceil}=\exp(-\omega(\log m))$. A
union bound over all $O(m\log m)$ components leaves at most
$\lceil\log\log m\rceil$ intervals per component (including the final
unfinished one) with probability $1-o(1)$.

In each interval set aside the crossing job, if any. The remaining
raw short jobs have a full-menu schedule of makespan at most $D_0$.
Some raw jobs may list machines outside this component. Delete from
the schedule all jobs that were not accepted as internal jobs in the
interval. Each remaining job has its entire menu in the component,
so this restriction gives a schedule on the component's own vertices.
The crossing job, if accepted, adds at most one unit, and orienting
the top-level merge forest adds at most one more. Applying
\eqref{eq:mw-cmp} with $D=D_0+2$ to the same $q$ final top-level
vertices in every interval multiplies their weight sum by at most
$4/3$ each time. Starting from unit weights gives the claimed bound
$q(4/3)^{\lceil\log\log m\rceil}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:attempt}]
On the high-probability events above, $J=O(\log\log m)$ and
$\log q=O(\log\log m)$ for every combined component. Applying
Lemma~\ref{lem:carry} to both lower-parity weight vectors and
Lemma~\ref{lem:remaining}(ii) to the top vector, and converting weights
to loads via $\log(1+c/\sigma)\ge c/(2\sigma)$ for $c\in(0,1]$, yields
maximum main load $M=O(\log\log m)$. Lemma~\ref{lem:remaining}(i) bounds
tiny work across all levels by $40(J+1)=O(\log\log m)$ and top-level
diffuse work by $50(\log m)/y_J=O((\log\log m)^{1/4})$. Plugging
into~\eqref{eq:load-reduction} with Lemma~\ref{lem:private} bounds every
machine's physical load by $O(\log\log m)<C_{\mathrm{stop}}\log\log m$
for a sufficiently large absolute constant $C_{\mathrm{stop}}$ (verified
in Appendix~\ref{sec:private}). Since exceptional visits and
diffuse-conflict suppression also have probability $o(1)$, the auxiliary
process and Algorithm~\ref{alg:attempt} coincide with probability
$1-o(1)$.
\end{proof}

\section{From One Attempt to the Full Algorithm}\label{sec:scaling}

An attempt at a fixed cost scale may fail even when~\eqref{eq:pois-opt}
holds. Whenever an attempt aborts, we keep all assignments made so far
and restart at a larger scale on the unseen suffix; because the suffix
consists of fresh i.i.d.\ draws, Proposition~\ref{prop:attempt} applies
again at any sufficiently large scale.

Starting at the smallest positive processing time could require
arbitrarily many scale doublings. We first remove a rare tail of huge
jobs and round the remaining costs to a polynomial grid in $T$. At a
sufficiently large scale, ordinary failures are rare enough to pay for
doubling. A job that causes a larger jump is charged directly to the
optimum of the suffix that was unseen at the start of the attempt.
At the end we combine this algorithm with the fastest-machine policy
to handle bounded $m$ without specifying an asymptotic cutoff.

\subsection{Choosing a Scale and Restarting}\label{sec:restart}

Let $p_{\min}=\min_i p_i$ be the fastest processing time of a random
job, and write $p_{t,\min}=\min_i p_{ti}$ and
$p_{\max}=\max_{t\le T}p_{t,\min}$, so $p_{\max}\le\OPT_T$ on every
realization.

Choose the smallest
$b_{\mathrm{tail}}\in\{0\}\cup\operatorname{supp}(p_{\min})$ such that
$T\Pr(p_{\min}>b_{\mathrm{tail}})\le1/2$. Send every job with
$p_{t,\min}=0$ or $p_{t,\min}>b_{\mathrm{tail}}$ directly to a fastest
machine and treat its slot as empty thereafter. Counting realizations
with a unique job above $b_{\mathrm{tail}}$ bounds the expected tail
work by $2\E[\OPT_T]$ (which settles $b_{\mathrm{tail}}=0$), and
minimality gives $b_{\mathrm{tail}}=O(\E[\OPT_T])$
(Appendix~\ref{sec:benchmark}).

For $b_{\mathrm{tail}}>0$, set $\Delta=b_{\mathrm{tail}}/T$. For each
remaining job $t$, define rounded processing times $\tilde{p}_{ti}$ by
setting $\tilde{p}_{ti}=\infty$ if $p_{ti}>Tb_{\mathrm{tail}}$, and
otherwise letting $\tilde{p}_{ti}$ be the smallest power of two at least
$\max\{1,p_{ti}/\Delta\}$. This confines all finite rounded costs to
powers of two in $[1,2T^2]$, so at most $O(\log(2T))$ scales are ever
needed. Empty slots contribute zero work and have minimum $0$. Write
$Q=\E[\OPT_T(\tilde{p})]$ for the expected optimum in rounded units
(used only in the analysis). Raising very small entries to $\Delta$ adds
at most $T\Delta=b_{\mathrm{tail}}$ load, and
Appendix~\ref{sec:benchmark} shows that
\begin{equation}\label{eq:round-scale}
 \Delta Q\le 2\E[\OPT_T]+b_{\mathrm{tail}},\qquad
 \Delta(1+Q)=O(\E[\OPT_T]).
\end{equation}

Let $G$ be the smallest power of two strictly greater than $2T^2$. Since
$p_{t,\min}\le b_{\mathrm{tail}}=T\Delta$ for every remaining job, all
rounded minima are at most $2T$, so at scale $G$ sending all remaining
jobs to fastest machines incurs total rounded load less than $G$. At any
smaller power-of-two cost scale $g$, call a row with minimum above $g$
an \emph{outlier at scale $g$}, and treat outliers as empty slots during
preprocessing. On every other nonempty row, retain entries at most $g$
and divide them by $g$; merge identical normalized vectors and give each
resulting type rate $2T$ times its unconditional probability in the
original draw. At every restart we keep the original horizon $T$ and
these unconditional probabilities, even when fewer than $T$ slots
remain.

An outlier arrival certifies that the rounded optimum exceeds $g$, so we
jump directly to its rounded minimum. Because all scales are powers of
two, every restart at least doubles $g$, and no scale exceeds $G$. We
keep all assignments and stop after the last job, recording any scale
increase triggered by the final job, as summarized in
Algorithm~\ref{alg:full}.

\begin{algorithm}{Scheduling the rounded jobs}\label{alg:full}
\noindent If $b_{\mathrm{tail}}=0$, send every job to a fastest machine
and stop. Otherwise use the grid above. After processing the last job,
record any change of scale and stop before further preprocessing.
\begin{enumerate}[label=\textup{\arabic*.}]
\item Initialize $g=1$. Every restart returns to Step~2 with the updated
value of $g$.
\item If $g=G$, send all remaining jobs to fastest machines and stop.
Otherwise initialize a fresh attempt at scale $g$ as in
Algorithm~\ref{alg:attempt}. If preprocessing fails, double $g$ and
restart before reading another job.
\item Read the next job $t$. If $p_{t,\min}=0$ or
$p_{t,\min}>b_{\mathrm{tail}}$, send it to a fastest machine and repeat
Step~3. If instead $\min_i\tilde p_{ti}>g$, send it to a fastest
machine, set $g\gets\min_i\tilde p_{ti}$, and restart.
\item Otherwise apply Algorithm~\ref{alg:attempt}, counting
$\tilde p_{ti}/g$ as the load on the receiving machine $i$. If the
attempt aborts, keep this assignment, double $g$, and restart.
Otherwise return to Step~3.
\end{enumerate}
\end{algorithm}

To analyze these restarts, we show that once the scale reaches $16Q$,
the normalized table satisfies assumption~\eqref{eq:pois-opt} and
ordinary attempt failures become rare.

\begin{lemma}\label{lem:goodscale}
At every scale $g\ge16Q$, the normalized table satisfies
\eqref{eq:pois-opt}. Moreover, on any fresh suffix of at most $T$ slots
at such a scale (treating outliers as empty), the probability of an
attempt failure is at most $1/8$ for sufficiently large $m$.
\end{lemma}

By Markov's inequality, the rounded optimum of $T$ slots is at most $g$
with probability at least $15/16$, on which event the normalized optimum
is at most $1$. Splitting a block each time this optimum first exceeds
$1$ yields a constant expected optimum even for $\Poi(2T)$ slots, and
the failure bound follows by the Poisson coupling of
Section~\ref{sec:norm} (Appendix~\ref{sec:benchmark}).

\subsection{The Competitive Ratio}\label{sec:together}

To handle bounded $m$ without an explicit asymptotic cutoff, if $m<16$,
$J=0$, or $y_J>\log m$, we send every job to a fastest machine;
otherwise we simulate Algorithm~\ref{alg:full} (including its tail rule)
and the fastest-machine policy in parallel, measuring both virtual
schedules in the original processing times. On each arrival we update
both virtual schedules and execute the assignment of the policy with
smaller current virtual makespan (breaking ties deterministically).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume first that $m$ is sufficiently large. The case
$b_{\mathrm{tail}}=0$ follows from the tail bound, so suppose
$b_{\mathrm{tail}}>0$ and analyze Algorithm~\ref{alg:full} on the
rounded jobs. Apart from a job triggering an outlier restart, each
visited scale $g$ contributes at most
$(C_{\mathrm{stop}}\log\log m+1)g$ rounded load on each machine
(counting at most $g$ from the job causing an abort). Charge each
outlier job to the next scale, which covers its cost; each scale
receives at most one such charge. Because scales at least double, the
final rounded makespan is $O((\log\log m)\,g_{\mathrm{last}})$, where
$g_{\mathrm{last}}$ includes any scale increase recorded on the final
job.

Set $g_\star=\max\{1,16Q\}$. The first scale reached at or above
$g_\star$ (taken as $0$ if never reached) is at most
$2g_\star+\OPT_T(\tilde{p})$: doubling from below $g_\star$ reaches at
most $2g_\star$, while an outlier jump reaches that job's rounded
minimum, which is at most $\OPT_T(\tilde{p})$.

Consider an attempt starting at scale $g\ge g_\star$, conditioned on the
history up to its start, and let $g_{\mathrm{next}}$ be the next scale
entered or recorded (or $0$ if none). An ordinary failure would still
occur if outliers were treated as empty, since no outlier has yet
arrived in this attempt; by Lemma~\ref{lem:goodscale}, ordinary failures
contribute at most $2g/8$ to the conditional expectation of
$g_{\mathrm{next}}$. An outlier jump is bounded by the rounded optimum
of the unseen suffix of at most $T$ fresh draws, whose expected value is
at most $Q$. Hence
\[
 \E[g_{\mathrm{next}}\mid\text{history at the start of }g]
 \le 2g/8+Q \le 5g/16.
\]
Iterating this bound shows that the expected sum of all scales at or
above $g_\star$ is at most $(2g_\star+Q)/(1-5/16)$. Since
$g_{\mathrm{last}}<g_\star$ if the threshold is never reached, we obtain
$\E[g_{\mathrm{last}}]=O(1+Q)$. Converting back to original units
via~\eqref{eq:round-scale} and adding the tail jobs establishes the
$O(\log\log m)$ competitive ratio for Algorithm~\ref{alg:full}.

For the parallel combination, each virtual policy contributes at most
the smaller of the two final virtual makespans: at the last arrival (if
any) on which we follow that policy, its virtual makespan bounds its
entire contribution and is the smaller of the two at that time. The
combined policy thus incurs at most twice the better final makespan.
Since the fastest-machine policy costs at most
$\sum_t p_{t,\min}\le m\OPT_T$, this covers bounded $m$ as well.
\end{proof}

\section{Conclusion}\label{sec:conclusion}

The classical two-choice lower bound already captures the worst-case
dependence on $m$ for i.i.d.\ jobs on unrelated machines when the
horizon and a finite distribution are given. Our algorithm uses the
distribution in two distinct ways: mean loads suffice to construct
deterministic default routes, whereas controlling overflow requires
testing how much probability the distribution places on job types that
are simultaneously expensive under a common set of vertex prices.

Online, separating tiny and diffuse assignments from heavy comparisons
allows the remaining comparisons to split cleanly by role. Merge jobs
use single pairs forming a forest at each level, admitting a unit-load
offline schedule, while internal jobs keep their full precomputed menus
so that fixed-set overload bounds apply once we decouple random group
formation via candidate streams and closure records. Combined with early
retirement to a top level and carrying weights across levels, this
achieves the optimal $O(\log\log m)$ competitive ratio deterministically
while keeping worst-case total running time to $N^{1+o(1)}$.

\section*{AI Disclosure}

Through a series of interactions with AI tools, we first studied online graph balancing with arbitrary processing times and i.i.d.\ arrivals from an arbitrary distribution. With further assistance from AI tools, we extended the result to online load balancing on unrelated machines. We also used AI tools to check the mathematical arguments and revise parts of the manuscript. The authors take full responsibility for the contents of this paper.

\appendix
\counterwithin{theorem}{section}
\renewcommand{\theHtheorem}{app.\Alph{section}.\arabic{theorem}}

\section{Private Assignments and Deterministic Rounding}\label{sec:private}

Throughout the appendices, we instantiate the absolute constants from
the main text explicitly as
\[
 y_0 = 10^6 \log\log m,\qquad
 D_0 = 10^{30},\qquad
 C_{\mathrm{stop}} = 10^{45},
\]
and prove Lemma~\ref{lem:private} below with the explicit bounds
$\sum_{c:\,a(c)=a}\lambda_c b_c\le1000$,
$\sum_{c:\,a(c)=a}\lambda_c\le1000\log m$, and private physical load at
most $u+513(1+u)$ when no anchor incurs more than $u$ private work.
For completeness, in the proof of Proposition~\ref{prop:attempt},
$J\le2\log\log m$ and $\log q\le6\log\log m$ for sufficiently large
$m$. The two bounds in~\eqref{eq:parity-load} and the top-level bound
of Lemma~\ref{lem:remaining}(ii) give $M\le10^{34}\log\log m$ in
total. Thus both the private work $u$ per anchor and the non-private
load per machine are at most $10^{35}\log\log m$ on the events in that
proof. Adding the latter to $u+513(1+u)$ gives a physical load of at
most $515\cdot10^{35}\log\log m+513<C_{\mathrm{stop}}\log\log m$.

We round a fractional assignment $f$ of the mean demand to obtain the
private rules of Lemma~\ref{lem:private}; Appendix~\ref{app:batch} uses
the same rounding lemma for comparison schedules. Throughout the
appendices we use the Poisson moment-generating identity: for
independent Poisson variables $N_c\sim\Poi(\lambda_c)$,
\begin{equation}\label{eq:pois-mgf}
 \E\exp\!\left(\sum_c a_c N_c\right)
 =\exp\!\left(\sum_c\lambda_c(\ee^{a_c}-1)\right).
\end{equation}

\subsection{Fractional Assignment and Rounding}\label{sec:private-proof}

Initialize $w_i=1$ for all machines $i\in[m]$ and make
$K_0=\lceil\log_2(2m)\rceil$ passes over the normalized table in a fixed
order. In each pass, route mass $\lambda_c$ for row $c$ in chunks: pick
an eligible machine $i$ minimizing $c_i w_i$, send enough mass $d$ to
add $1$ unit of work (or exhaust the remaining mass), and update
$w_i\gets w_i(1+dc_i/40)$. Abort if the accumulated work on any machine
exceeds $128K_0$. Upon completion, dividing the total mass routed from
$c$ to $i$ by $K_0\lambda_c$ yields fractions $f_{ci}$ satisfying
$\sum_i f_{ci}=1$ and $\sum_c\lambda_c c_i f_{ci}\le128$.

This procedure uses only the table. To rule out an abort
under~\eqref{eq:pois-opt}, compare each full or partial pass with the
reference fractions $x_{ci}$ in~\eqref{eq:mean}. For
$\Phi=\sum_i w_i$,
\[
 \Phi_{\mathrm{end}}-\Phi_{\mathrm{start}}
 \le\frac{1}{40}\sum_c\lambda_c\sum_i x_{ci} c_i w_i^{\mathrm{end}}
 \le\frac{1}{2}\Phi_{\mathrm{end}},
\]
bounding each increment by the final weights as in~\eqref{eq:mw-cmp}.
Hence $\Phi\le m2^{K_0}$ even at a proposed abort. Each chunk adds at
most one unit of work, so $\log(1+dc_i/40)\ge dc_i/80$, and the work on
any machine is at most $80\log(m2^{K_0})\le160K_0\log 2<128K_0$, ruling
out an abort. A heap over the eligible entries of the current row requires only one
key update per chunk; with $O(mK_0)$ full chunks and at most one partial
chunk per row per pass, the procedure runs in time linear in the sparse
table size up to logarithmic factors, even on an abort
(Appendix~\ref{app:time}).

We round the fractions $f_{ci}$ deterministically. After a dyadic
approximation, we adapt the bitwise rounding method of Doerr et
al.~\cite{dfko} to control every prefix of each column in
decreasing order of weight. Appendix~\ref{app:batch} applies the same
lemma to fractional comparison schedules.

\begin{lemma}[Deterministic rounding]\label{lem:rounding}
Let $f$ be a nonnegative matrix with integer row sums and nonnegative
weights $w_{ci}$ on its support. There exists an integral matrix $n$ on
the same support (allowing entries to become zero) with the same row
sums such that, for every nonempty column $i$,
\[
 \sum_c n_{ci}w_{ci}\le
 2\sum_c f_{ci}w_{ci}+\max_{c:\,f_{ci}>0}w_{ci}.
\]
The matrix $n$ can be computed in time linear in the number of nonzeros
up to logarithmic factors in the dimensions and maximum row sum.
\end{lemma}
\begin{proof}
Retain all integer parts. In a given row, write $v_i$ for the fractional
remainders, whose sum $d$ is an integer. Let $M_0$ be the number of
columns and choose a power of two $P\in[2M_0,4M_0)$. Distribute $Pd$
ticks in column order, capping column $i$ at
$\lfloor P\min\{1,2v_i\}\rfloor$ ticks. If at least $d$ caps equal $P$,
this succeeds immediately. Otherwise, with $r<d$ full caps, the
remaining mass is at least $d-r$ and the remaining caps sum to at least
$2P(d-r)-M_0\ge P(d-r)$. Dividing by $P$ yields a dyadic matrix
dominated entrywise by $2v_i$.

Sort each column in decreasing order of weight. At denominator $2^{b_0}$,
pair the odd numerators in each row in fixed order (their number is even
because the row sum is integral), and in each column pair them
consecutively in sorted order, leaving the last unpaired if needed. The
union of these pairings decomposes into alternating paths and even
cycles. Alternately adding and subtracting $1$ along each component
(with a deterministic starting sign) makes every numerator even,
preserves all row sums, and alters every sorted column prefix by at most
$2^{-b_0}$ because complete column pairs cancel. Repeat with half the
denominator until all entries are integral. The total error on each
sorted column prefix is strictly less than $1$. Summation by parts
bounds the weighted cost increase by the largest weight in the column,
and restoring the integer parts proves the bound. Bulk tick allocation,
a single sort, and one scan of the nonzeros per bit (finding integer
parts via binary search up to the row demand) achieve the stated running
time.
\end{proof}

\subsection{Single-Machine, Cyclic, and Direct Routes}\label{sec:private-routes}

\begin{proof}[Proof of Lemma~\ref{lem:private}]
The additive term in Lemma~\ref{lem:rounding} is the largest item weight
in a column. We keep this weight at most $1$ by treating a low-rate row
as a single item and a high-rate row as a cycle with one item per
position.

For types with $\lambda_c\le1$, round the corresponding rows of $f$
using weights $\lambda_c c_i$. All rows rounded to machine $i$ share a
single anchor that routes them privately to $i$ with private cost
$b_c=c_i$, giving total mean work at $i$ at most $2\cdot128+1=257$. If
$b_c\le1/\log m$, we bypass the anchor and always route type $c$
directly to $i$.

For types with $\lambda_c>1$, set $n_c=\lceil\lambda_c\rceil$ and round
the matrix with entries $n_c f_{ci}$ using weights $c_i$ on eligible
entries. Let $n_{ci}$ be the resulting counts. They sum to $n_c$
in row $c$. Write $W_{ci}=n_{ci}c_i$ on eligible entries and
$W_{ci}=0$ elsewhere. Since $n_c\le2\lambda_c$, the rounding guarantees
$\sum_c W_{ci}\le 2\cdot 2\cdot128+1=513$. In machine order, give
machine $i$ a run of $n_{ci}$ positions in the cycle. We store only
the run lengths and take the next position for each private job.
Type $c$ has its own anchor with cost $b_c=1/\lambda_c$. If
$\lambda_c\ge\log m$ or $\max_i W_{ci}\le\lambda_c/\log m$, we bypass
the anchor and run all occurrences directly on the cycle.

For a retained cyclic anchor, $r$ private jobs traverse at most
$1+r/n_c\le1+r/\lambda_c$ cycles (counting a partial cycle as a whole
one). If no anchor incurs more than $u$ private work, cyclic assignments
therefore add at most $513(1+u)$ load to each machine, on top of at most
$u$ from the single-machine anchor. Every retained cyclic type satisfies
$W_{ci}>1/\log m$ for some $i$, so there are at most $513m\log m$ such
anchors. The explicit bounds
$\sum_{c:\,a(c)=a}\lambda_c b_c\le1000$ and
$\sum_{c:\,a(c)=a}\lambda_c\le1000\log m$ (proving~\eqref{eq:anchor})
follow from the single-machine mean bound $257\le1000$ and the unit mean
at each cyclic anchor.

Finally, for bypassed cyclic types, the direct load on machine $i$ is at
most $\sum_c W_{ci}(1+N_c/\lambda_c)$ for independent Poisson counts
$N_c\sim\Poi(\lambda_c)$. Its deterministic part is at most $513$, while
its random part has mean at most $513$ and jump sizes at most
$513/\log m$ (since either $W_{ci}/\lambda_c\le1/\log m$, or
$\lambda_c\ge\log m$ and $W_{ci}\le513$). Bypassed single-machine types
have mean at most $257$ and jumps at most $1/\log m$. At
$\theta=(\log m)/513$, the combined random contribution $X_i$ satisfies
\[
 \E[\ee^{\theta X_i}]\le\exp\!\big(770(\ee-1)\theta\big)
\]
by~\eqref{eq:pois-mgf}. Applying Markov's inequality at threshold
$2\cdot10^4-513$ and taking a union bound over all $m$ machines gives
failure probability $O(m^{-20})$.
\end{proof}

\section{Component Trees, Witnesses, and Cross-Component Traffic}\label{app:attempt}

\subsection{Root Credits and Component Trees}\label{app:credits}

\begin{proof}[Proof of Lemma~\ref{lem:credits}]
We induct over updates, starting from singletons. First observe that in
any lower component (whether live or frozen at retirement), from any
tree reaching all its anchors we can reach any specified touched copy
$(i,j)$, even if $(i,j)$ closed or retired without ever sharing. Indeed,
at its first heavy contact, $(i,j)$ was an untouched singleton; that
contact joined it to its caller, and the caller stays in the same lower
component because lower components never split. Moreover, that first
contact was uncharged (a single job adds at most $1$ unit of local work,
so immediate sharing occurs only at $\mathrm{fwd}_j=0$). Appending that
first contact from the caller to $(i,j)$ costs (before edge fees) at
most $y_j/100$ in the search tree and $0$ in the probability tree. In
each case below, we prune the union of the indicated paths to an outward
tree.

Consider a contact from anchor $a$ to copy $(i,j)$ and set $y=y_j$. We
account first for the contact itself and then for any resulting sharing,
closure, or promotion.

First, suppose $(i,j)$ is newly touched. An existing root requires no
new destination unless $(i,j)$ shares immediately, in which case
$\mathrm{fwd}_j(a,i)=0$ (a single job cannot push $u_{i,j}>1$) and
appending $(a,(i,j))$ costs $0$ in both trees. Starting from $(i,j)$
costs $y$ to reach $a$, and the $8y$ credit at $a$ leaves at least
$7y>6y$ for $(i,j)$.

Next, suppose $(i,j)$ was already touched in a different live component.
From any root on the side of $a$, cross from $a$ to $(i,j)$ at cost at
most $y/100$ and follow the other tree rooted at $(i,j)$, where
the credit of at least $6y$ absorbs the crossing. From any root on the side of $(i,j)$,
append $(i,j)$ if needed (cost at most $y/100$) and cross from $(i,j)$
to $a$ at cost $y$; the $8y$ credit at $a$ covers both steps. If $(i,j)$
becomes shared, the resulting tree already reaches it.

Suppose instead that $a$ and $(i,j)$ already belong to the same live
component. Then only a newly shared copy requires a new destination: the
search tree uses the current forward link and pays $\mathrm{fwd}_j(a,i)$
from the new budget increment, whereas the probability tree reaches
$(i,j)$ at zero forward cost via its first contact (whose anchor already
lies in the same component), avoiding charged services.

When $(i,j)$ becomes ever-shared and links to all previously ever-shared
copies of machine $i$ (including closed and retired ones), trees on the
two sides concatenate at zero cost because their common physical machine
label is already a required destination on both sides. If the resulting
highest ever-shared level $h$ satisfies $h\ge j'+2$ and closes an
ever-shared copy at level $j'$, start at the level-$h$ copy for free;
its credit (whether open or already closed) is at least
$6y_h\ge24y_{j'}>17y_{j'}$, covering the closed copy's credit. If any
ever-shared copy of $i$ is already retired, apply the retired case first
and freeze the incoming side immediately prior to attachment.

Finally, account for promotions. After a contact with a closed,
unretired copy $(i,j)$, the preceding step already maintains
$T_C((i,j))+17y\le s_C$
(even if the contact merged two live components); a tree from $a$
crosses to $(i,j)$ at cost at most $y/100$ and follows the tree rooted
at $(i,j)$, leaving at least $16y=8y_{j+1}$ credit at $a$, while every
other root $v\ne a$ already reaches $a$ and keeps its credit unchanged.
Activation and balance closure each increase any single root's credit by
at most $20y$ at the charged level, and because~\eqref{eq:root-credit}
holds separately for each root, one budget increment covers every member
of the closing group.
\end{proof}

\subsection{Combining Retired Components and Top-Level Covers}\label{app:frozen}

We first formalize the auxiliary graph of \emph{combined components}
summarized in Section~\ref{sec:roots}. At any prefix, its vertices
include one \emph{piece} for each live lower component and one for each
retired component as it stood at budget retirement or immediately prior
to attaching to a retired side (ignoring inactive singletons); by
Section~\ref{sec:roots}, every piece $P$ has budget $s_P\le34y_J$. We
connect these pieces using two kinds of edges. For each attachment
to a retired piece, we retain one edge. If the caller contacts a
retired copy, we keep that contact. If $(i,j)$ first shares and
finds retired ever-shared copies of $i$, we keep one representative
link to any of them and label it by the incoming level $j$. The
older ever-shared copies are already connected. In addition, we include
top-level machine vertices (kept separate from lower copies, since top
weights never link to lower weights) and add an edge for every top-level
merge job. The connected components of this graph are the \emph{combined
components}, each with total weight $s=\sum_P s_P$ summed over its
pieces; combined components can only grow or merge over time.

Combined components immediately supply the isolated coordinate sets
required by Lemma~\ref{lem:carry}. Fix a final combined component $C$
and one lower parity, and let $V$ consist of all weight coordinates
appearing on at least one main menu of this parity in $C$. Every machine
copy on a main menu is ever-shared, so all other ever-shared copies of
that machine (including every copy on a main menu of this parity) are
permanently linked to it and therefore lie in $C$; each anchor also
belongs to a single lower component. Thus every main comparison of this
parity touching a coordinate in $V$ belongs to $C$ along with its entire
group (local service in another component leaves weights unchanged).
This proves isolation for every nonempty $V$. We apply
Lemma~\ref{lem:carry} when the balance tests are also in force,
as they are in the absence of exceptional visits.

\begin{proof}[Proof of Lemma~\ref{lem:frozen}]
For a live anchor,~\eqref{eq:root-credit} gives $s\ge8y_r$. A piece
that retires by attachment may have budget below $8y_J$. Following
attachments back to successively earlier retirements leads to a
piece that retired at the budget threshold. Hence the \emph{combined}
component containing any retired piece has weight at least $8y_J$.

We first prove~(i) by constructing the spanning probability tree.
Contract each piece and temporarily omit the top links. The retained
attachments form a forest preserving connectivity: a piece retiring at
the budget threshold starts a tree; a piece retiring by contact attaches
by a single edge to an older tree; and for a retirement by sharing, all
older ever-shared copies of that machine have already been linked by the
algorithm and inductively lie in one tree, so the single representative
edge retained above joins the incoming piece to that tree (where the
incoming piece includes any live union and sharing charge incurred prior
to attachment). A contact from an incoming piece $P$ costs at most
$y_j\le s_P/8$ in either direction by the caller's credit, and an
identification costs $0$, so all attachments together cost at most
$s/8$. A live component has no top links; if there are $n_0\ge1$ retired
trees, their roots give $s\ge8n_0 y_J$, and contracting each tree,
taking a spanning tree of the top links, and pruning physical leaves
retains at most $2n_0-2$ top links of total cost at most
$2n_0 y_J\le s/4$.

Now expand the forest and orient the resulting tree of pieces and top
vertices away from the designated anchor. Inside each piece, use the
probability tree of Lemma~\ref{lem:credits} rooted at its entry vertex;
any touched copy needed as an exit is reached for free via its first
uncharged contact (by the opening observation of
Appendix~\ref{app:credits}). The total reverse cost is therefore at most
$s+s/8+s/4\le2s$. Projecting all copies (including top vertices) to
their physical labels preserves reachability, and taking an outward
spanning tree with machine leaves pruned can only decrease the cost. The
surviving edges retain their contact levels and use distinct arrivals
(each job selects at most one heavy target and a tree uses at most one
direction of any link). Even when a charged service triggers an
attachment, the attachment itself is a free identification, and the tree
reaches the newly shared copy through its first, uncharged contact.

To prove~(ii), return to the unoriented tree of pieces and top vertices
before expanding the pieces. Give piece $P$ weight $2s_P$, an attachment
at level $j$ weight $2y_j$, a top edge weight $y_J$, and top physical
vertices weight $0$. Attachments occur only at levels $j<J$, so
$2y_j=y_{j+1}\le y_J$ and the total weight is $O(s)$ (even for an
attachment by identification, the incoming shared copy has credit
$6y_j\le s_P$). Take any connected subtree containing an anchor and root
it at any of its anchors. Within each piece, the search tree from the
entry vertex costs at most $s_P$ before edge fees. A top edge costs at
most $y_J$ in either direction. For an attachment by sharing, both
endpoints are ever-shared and hence already required destinations
within their pieces. Even if the older copy lies at a higher level,
the identification costs zero. For an attachment by contact, crossing
the link costs at most $y_j$. If an unshared copy is needed as an
exit, it lies at that same level $j$ and we can append its first
contact at cost at most $y_j/100$. The weight $2y_j$ covers both costs.

We pay edge fees after joining the trees. If the included pieces
contain $t$ anchors in total, projecting onto physical labels, taking
an outward spanning tree, and pruning physical leaves retains at most
$2t-2$ edges. Their fees are at most $2t\log\log m\le\sum_P s_P$ by
activation charges. The unused half of the piece weights thus covers
all edge fees, including those between pieces. The subtree's weight
therefore bounds the search cost from any of its anchors.

Finally, root the full tree and decompose it bottom up. At each node,
collect residual child branches together with their incident edges.
Count only the branches and edges toward a threshold of $32y_J$.
Whenever they reach this threshold, output the collected branches
together with the node and start a new collection. The node can thus
appear in several outputs. Pass it and any remaining branches of
weight below $32y_J$ to the parent. Each node weighs at most $68y_J$
and each edge at most $y_J$, so an incoming
branch weighs at most $(32+68+1)y_J=101y_J$. Each output weighs at most
$(32+101+68)y_J<256y_J$ and permanently removes at least $32y_J$ of
branch weight. Outputting the remainder at the root, restricting each
output to its top-level anchors, and dropping empty sets yields
$O(1+s/y_J)$ tested blocks covering all top-level anchors.
\end{proof}

\subsection{The Auxiliary Process and Local Witnesses}\label{sec:split}

We use the independent raw streams of Section~\ref{sec:histories}.
Direct routes outside the anchor system retain their original
independent processes. All decisions about a raw point use the
state just before it arrives. In particular, a heavy contact
uses $\RR$ precisely when its selected copy $(i,j)$ is open and
local, its lower component already contains the caller $a$,
$\mathrm{fwd}_j(a,i)>0$, and $u_{i,j}+c_i>1$. We check these
conditions before any attachment triggered by sharing. All other
heavy contacts, including top merges, use $\SSS$.

For each lower pair $(a,j)$ use two independent uniform $[0,1]$
marks at each tick of its rate-$\rho_j$ clock, independently over
ticks and of all streams. Recall that $R_{aj}$ sums the rates
$u_{ai}^{(j)}$ over occupied slots while $a$ is at level $j$ and
is zero otherwise. When $0<R_{aj}\le\rho_j$, use the first mark
to accept with probability $R_{aj}/\rho_j$ and the second to choose
a conflicting type in proportion to its rate. Reject all other
ticks. Up to the first excess $R_{aj}>\rho_j$, every type has
conditional arrival rate $\lambda_c$ in every state, so the next
waiting time and type have the same joint law as under the original
Poisson input.
To couple the inputs, use the accepted arrivals up to the first
state with $R_{aj}>\rho_j$ for some pair and continue the original
input with fresh independent Poisson increments thereafter.
In this auxiliary process the physical load guard is off, and groups
meeting $Z_j$ at level $j<J$ skip the balance test.

We now prove the three technical claims used in the proof of
Lemma~\ref{lem:witness}, bounding the closure, sharing-charge, and tree
factors in~\eqref{eq:witness-sum} in turn. Fix $a_0,r,s_0$, and $U$ as
in Lemma~\ref{lem:witness}. For the first factor, condition on
$\mathcal G_U$, the initial private and raw $\SSS,\RR$ streams on $U$,
which fixes the chronological grid and the validity of every proposed
description while leaving the lower internal streams and conflict clocks
unexposed.

\begin{claim}\label{clm:replay}
On $E_U$, the actual history supplies a valid description $\xi$
satisfying $H_\xi$ with $P(\xi)=P$. Moreover, whenever $B_U$ holds,
\begin{equation}\label{eq:desc}
 \sum_{\xi\ \mathrm{valid}}\ee^{100P(\xi)}
   \Pr(H_\xi\mid\mathcal G_U)
 \le 2\ee^{10Jt}.
\end{equation}
\end{claim}
\begin{proof}
Fix the exposed streams $\mathcal G_U$ under the count bounds $B_U$,
and run the replay decoder of Section~\ref{sec:histories}. On $E_U$,
fix a witnessing prefix and, in chronological order, record $(q,a)$ for
each balance closure in the component's history, choosing $a$ to be the
caller of the main job that triggered the closure (which is still at the
closing level just before the closure, even if other members have
already advanced). We verify by induction that before each grid point
processed by the decoder, the actual run and the replay agree on the
lower state needed for heavy dispatch in the components of activated
anchors in $U$. This holds initially. Up to the witnessing prefix of
$E_U$, no contact or shared identification can link one of these
components to an outside anchor, since the link would persist. If a list
scan encounters a copy held outside $U$, neither run can skip it (the
copy lies outside the caller's group in the actual run and is untouched
in the replay); both runs assign this contact to $\SSS$ and reject an
$\RR$ point, and an accepted $\SSS$ point would create the forbidden
outside link. Likewise, whenever a local copy becomes shared, all
previously shared copies of that machine must already belong to
components with anchors in $U$ (else sharing would create an outside
attachment). Thus both runs take the same grid action. A closure caused
by the grid action itself is the first record in its gap, and no
further lower-level union involving $U$ occurs in the gap through the
witnessing prefix. If a component retires during the gap, no later
record in the gap involves it. Deferring budget retirement until the gap
ends therefore preserves the recorded groups and restores agreement
before the next grid point. Top assignments never alter the lower
state, and in the final gap we recover all closures through the
witnessing prefix. Moreover, each first contact uses $\SSS$, so under
$B_U$ every closing group contains at most $t\log^2 m<k$ copies, and
Lemma~\ref{lem:closing} therefore implies $H_\xi$ for the actual
description (with $P(\xi)=P$).

For the probability bound, condition only on $\mathcal G_U$, summing
over all valid descriptions $\xi$ without conditioning on $E_U$ or on
which description occurred. Under $B_U$, there are $O(t(\log^2 m+1))$
grid points, giving at most $(\log m)^{30r_0}$ descriptions with $r_0$
closures. For any fixed valid $\xi$, $\mathcal G_U$ determines each
decoded closing group at level $j$ and its anchor set $B$ (a tested
block disjoint from $Z_j$), while the lower internal streams and
conflict clocks retain their original independent laws.
Applying~\eqref{eq:pressure} with $b=1$ to the full sample of short
types on $[0,1]$ and the Poisson factorial moment bound to each conflict
clock bounds the conditional probability of either alternative in
$H_{B,j}$ by
\[
 \exp(10|B|-10^5 y_j)+|B|\rho_j^K/K!
 \le \exp(10|B|-9000y_j).
\]
At each level, closing groups have disjoint anchor sets, and different
levels use independent streams, so these bounds multiply across all
decoded closures. Since the anchor counts sum to at most $Jt$,
weighting by $\ee^{100P(\xi)}$ and summing over all valid descriptions
yields
\begin{align*}
 \sum_{\xi\ \mathrm{valid}}\ee^{100P(\xi)}
   \Pr(H_\xi\mid\mathcal G_U)
 &\le \ee^{10Jt}\sum_{r_0\ge0}(\log m)^{30r_0}\ee^{-8900r_0 y_0} \\
 &\le 2\ee^{10Jt}. \qedhere
\end{align*}
\end{proof}

For the sharing charges we condition only on $\SSS$. This fixes
the set $M_U$ of candidate machines and the maximum charge $z(c)$
for each type. The sum $D^+$ over raw $\RR$ points is then a
Poisson sum with these fixed coefficients.

\begin{claim}\label{clm:sharing-mgf}
On $E_U$, we have $D\le D^+$. Moreover, whenever every anchor in $U$ has
at most $\log^2 m$ raw $\SSS$ points on $[0,1]$,
\begin{equation}\label{eq:extra-mgf}
 \E[\ee^{5D^+}\mid\SSS]\le\ee .
\end{equation}
\end{claim}
\begin{proof}
Every charged service triggers sharing on a copy touched earlier, whose
first contact lies in $\SSS$. Hence every charged service targets a
machine in $M_U$, giving $D\le D^+$ on $E_U$. Under the $\SSS$ raw count
bound on $U$, we have $|M_U|\le t(\log^2 m)(J+1)k\le(\log m)^{12}$.
Conditional on $\SSS$, the $\RR$ stream remains independent,
so~\eqref{eq:pois-mgf} and~\eqref{eq:fwd-rate} give
\begin{align*}
 \log\E[\ee^{5D^+}\mid\SSS]
 &= \sum_{c:\,a(c)\in U}\lambda_c(\ee^{5z(c)}-1) \\
 &\le \sum_{a\in U}\sum_{j<J}
      \sum_{\substack{i\in M_U:\,(a,i)\ {\rm heavy}\\\mathrm{fwd}_j(a,i)>0}}
      \lambda_{ai}^{(j)}\ee^{5\mathrm{fwd}_j(a,i)} \\
 &\le tJ|M_U|(\log m)^{-100} \le 1,
\end{align*}
using $2^{-200d}\ee^{5d}\le1$ for all $d>0$.
\end{proof}

For the tree factor we sum over the anchor sets and the trees
together. In $\mathcal F_{\SSS}(U,a_0)$ each edge specifies its
own raw occurrence, even if several edges use the same type.

\begin{claim}\label{clm:trees}
On $E_U$, the projected probability tree of Lemma~\ref{lem:frozen}(i)
belongs to $\mathcal F_{\SSS}(U,a_0)$. Moreover,
\begin{equation}\label{eq:tree-sum}
 \sum_{\substack{U\ni a_0\\ |U|=t}}
 \E\!\left[\sum_{\mathcal T\in\mathcal F_{\SSS}(U,a_0)}
      \ee^{-R_{\mathrm{rev}}(\mathcal T)}\right]
 \le (\log m)^{150t}.
\end{equation}
\end{claim}
\begin{proof}
Every edge of the projected probability tree of
Lemma~\ref{lem:frozen}(i) uses a distinct uncharged heavy contact (hence
a distinct raw $\SSS$ point on $U$), so this tree belongs to
$\mathcal F_{\SSS}(U,a_0)$ on $E_U$.

To prove~\eqref{eq:tree-sum}, we use a \emph{Poisson counting identity}
that also appears in Appendix~\ref{app:batch}. It is the single-type
case of the multivariate Mecke equation~\cite{lp}. For
$X\sim\Poi(\nu)$ and $n\ge d_0$,
\[
 \frac{n!}{(n-d_0)!}\Pr(X=n)=\nu^{d_0}\Pr(X=n-d_0).
\]
In a sum over ordered choices of $d_0$ distinct occurrences, the marked
points contribute a factor $\nu^{d_0}$ while the remaining count retains
its original Poisson law (for unordered choices, divide by $d_0!$;
applying the identity type by type handles repeated occurrences of the
same type).

Each pruned tree $\mathcal T\in\mathcal F_{\SSS}(U,a_0)$ has at most
$2t-2$ edges, each specified by a distinct point of $\SSS$. Fix its
ordered shape (at most $4^{2t}$ choices), vertex classes, and a level
for each edge (at most $\log m$ choices per edge). From a known anchor,
Appendix~\ref{sec:private} bounds the total arrival rate by
$1000\log m$, with at most $k$ machine choices per point. From a known
machine $i$ at level $j$,~\eqref{eq:traffic} bounds the discounted sum
over possible new anchors by
\[
 \ee^{-y_j}\sum_{a:\,(a,i)\ {\rm heavy}}\lambda_{ai}^{(j)}
 \le\tau^{-1}=(\log m)^{10}.
\]
Dropping label distinctness in these product sums simultaneously sums
over the choice of $U\ni a_0$ of size $t$. Including the level choice,
each link contributes at most $\log m$ times
$\max\{1000k\log m,(\log m)^{10}\}$ (at most $(\log m)^{11}$ for large
$m$), while the shape and vertex classes contribute $\exp(O(t))$,
yielding~\eqref{eq:tree-sum}.
\end{proof}

\subsection{Cross-Component Traffic}\label{sec:outside}

To prove Lemma~\ref{lem:remaining}(i), fix a level $j$, set $y=y_j$, and
let $I_a$ be the indicator that anchor $a$ activates and reaches at
least level $j$. Let $X_a\ge0$ be a sum over a raw stream at $a$
reserved for tiny assignments, successful lower diffuse proposals, or
top-level diffuse proposals (including all potential contributions on
$[0,1]$). The variables $X_a$ are mutually independent across anchors
and independent of all witness streams. We assume no independence
between $X_a$ and the promotion indicators $I_{a'}$. Successful
lower diffuse proposals, for example, can cause later conflicts.
To bound the exponential moment of $\sum_a I_a X_a$ on
$\mathcal{E}_{\mathrm{good}}$, we replace the events describing the
final components by the local witnesses of Lemma~\ref{lem:witness}.

\begin{lemma}\label{lem:external}
Write $\kappa_a=\log\E[\ee^{\theta X_a}]$ for $\theta>0$. If
$(\log^2 m)\max_a\kappa_a\le1$, then
\begin{equation}\label{eq:outside}
 \E\!\left[\ind_{\mathcal{E}_{\mathrm{good}}}
            \exp\!\left(\theta\sum_a I_a X_a\right)\right]
 \le\exp\!\left(3\ee^{-8y}\sum_a\kappa_a\right).
\end{equation}
\end{lemma}
\begin{proof}
Factor the exponential over the final combined components. For a
component with anchor set $U$, subtract $1$ from its factor and
telescope over its anchors, bounding the difference by
\[
 \sum_{a\in U} I_a(\ee^{\theta X_a}-1)
 \exp\!\left(\theta\sum_{a'\in U\setminus\{a\}} X_{a'}\right).
\]
Expand the product over components in these differences. On
$\mathcal{E}_{\mathrm{good}}$, each degree-$d$ term selects $d$
disjoint sets of at most $\log^2 m$ anchors, each with a distinguished
root $a$ reaching at least level $j$. We sum over ordered choices and
divide by $d!$. The sets in this sum are fixed candidates. We do not
condition on the final partition, which can depend on the proposals
whose contribution we are estimating.

For each fixed choice, on $\mathcal{E}_{\mathrm{good}}$ the component
with root $a$ and $I_a=1$ supplies the witness $W_U(a,j,0)$ of
Lemma~\ref{lem:witness}. Replace each component event by its witness and
drop $\mathcal{E}_{\mathrm{good}}$. The remaining exponential factor on
$U$ is independent of $W_U$ and has expectation
\[
 (1-\ee^{-\kappa_a})\exp\!\left(\sum_{a'\in U}\kappa_{a'}\right)
 \le 3\kappa_a,
\]
since $1-\ee^{-\kappa_a}\le\kappa_a$ and $|U|\max_{a'}\kappa_{a'}\le1$.
Independence on disjoint sets lets us multiply these bounds, after which
we drop disjointness. Summing~\eqref{eq:witness} over sizes for each
root bounds the degree-$d$ term by $(3\ee^{-8y}\sum_a\kappa_a)^d/d!$,
and summing over $d$ proves the lemma.
\end{proof}

Applying Lemma~\ref{lem:external} to each of the three cross-component
traffic streams now proves Lemma~\ref{lem:remaining}(i).

\begin{proof}[Proof of Lemma~\ref{lem:remaining}\textup{(i)}]
For any Poisson sum $X_a$ of mean $v_a$ with jumps at most $1/\theta$,
\eqref{eq:pois-mgf} gives $\kappa_a\le2\theta v_a$.

For tiny assignments, fix a machine $i$ and let $X_a$ be the total
processing time of raw tiny candidates at $a$ that would select $i$ at
level $j$. Then $v_a\le1000(\log m)\tau$, $\sum_a v_a\le\ee^y$, and
each jump is at most $\tau$. Taking $\theta=\log m$ gives
$(\log^2 m)\kappa_a\le2000(\log^4 m)\tau\le1$ and bounds the right-hand
side of~\eqref{eq:outside} by $\exp(6(\log m)\ee^{-7y})$. Exponential
Markov at threshold $40$ and a union bound show that every machine
receives at most $40$ units of tiny work per level on
$\mathcal{E}_{\mathrm{good}}$, except with probability $O(m^{-20})$.

For diffuse conflicts below the top, fix a lower level $j$ and an anchor
$a$. Whenever a raw successful-diffuse candidate at $a'$ would propose
$i$ at level $j$, add $u_{ai}^{(j)}$ to $X_{a'}$. Because the first
successful proposal occupies the slot, $\sum_{a'} I_{a'} X_{a'}$
dominates $R_{aj}$ throughout. Here $v_{a'}\le1000(\log m)\,2^{-y}$, and
since the tiny rule ran first,
\[
 \sum_{a'} v_{a'}=\sum_i u_{ai}^{(j)}\sum_{a'} u_{a'i}^{(j)}
 \le1000(\log m)\tau^{-1}\ee^y .
\]
At $\theta=2^{y/2}$, both $(\log^2 m)\max_{a'}\kappa_{a'}$ and the
exponent in~\eqref{eq:outside} are $o(1)$. Since
$\theta\rho_j\ge2^{3y/10}$, the probability on
$\mathcal{E}_{\mathrm{good}}$ that $R_{aj}>\rho_j$ ever occurs is at
most $\exp(o(1)-2^{3y/10})$, which sums to $o(1)$ over all anchors and
levels; hence no suppression occurs with probability $1-o(1)$.

Finally, for diffuse assignments at the top, fix a machine $i$ and let
$X_a$ count all raw top-level diffuse proposals from $a$ to $i$. Then
$v_a\le2^{-y_J}$, $\sum_a v_a\le\tau^{-1}\ee^{y_J}$, and
$\kappa_a=(\ee^\theta-1)v_a$. At $\theta=y_J/2$, we have
$(\log^2 m)\max_a\kappa_a=o(1)$ and
$\sum_a\kappa_a\le\tau^{-1}\ee^{3y_J/2}$. Applying~\eqref{eq:outside} at
threshold $50(\log m)/y_J$ and summing over all machines bounds the
maximum top-level diffuse load by
$50(\log m)/y_J=O((\log\log m)^{1/4})$ with probability $1-o(1)$.
\end{proof}

\section{Price Tests and the Construction of Lists}\label{app:listproofs}

We prove the backup-list guarantee of Lemma~\ref{lem:lists}. Recall
the fixed sample of $n$ draws in Section~\ref{sec:guarantee}, with
one distinct unit-cost default per type. The count of a given type
is $\operatorname{Bin}(n,1/n)$. Even if each default serves its
first $h=\lceil\log\log n\rceil$ jobs, a common backup receives at
least
\[
 n\Pr\{\operatorname{Bin}(n,1/n)=h+1\}
      = n\exp(-O(h\log h))=n^{1-o(1)}
\]
jobs in expectation if it takes all the overflow. At the other extreme,
giving each type a distinct single backup leaves two options per type.
For any fixed load bound $D$, a given type occurs more than $2D$
times with probability bounded away from zero as $n$ grows.

For the rest of the proof we return to the Poissonized sample.
We use two sets of prices. A test puts temporary prices
$(\alpha_a,\beta_i)$ on the vertices to identify types whose current
lists give them few inexpensive options. We first prove that passing
all the tests suffices for~\eqref{eq:pressure}. We then construct
lists using persistent purchase prices $\pi_0,\pi_1,\ldots,\pi_m$
to enforce the offered-work and exception bounds~\eqref{eq:traffic}.

\subsection{From Price Tests to Random Batches}\label{app:batch}

Fix a level $j\in\{0,\ldots,J\}$ (recall $y_j$ is the level scale and
$k=\lceil\log^6 m\rceil$ is the list-length limit). Assign each anchor a
nonnegative price $\alpha_a$ and each machine a nonnegative price
$\beta_i$ with total sum at most $1$. The \emph{score} of a type-$c$ job
on its full menu at level $j$ is
\begin{equation}\label{eq:score}
 d_c:=\min\!\left\{b_c\alpha_{a(c)},\,\min_{i\in F_j(c)} c_i\beta_i\right\}
\end{equation}
(with inner minimum $\infty$ if $F_j(c)=\emptyset$). In any schedule of
makespan $D$ on the full menus, total priced work is at most
$D\bigl(\sum_a\alpha_a+\sum_i\beta_i\bigr)\le D$, so any $n$ jobs of
score at least $d$ force makespan at least $nd$.

Write $\lambda(E):=\sum_{c\in E}\lambda_c$, call a price \emph{dyadic}
if it is $0$ or a power of two, and set $\delta:=10^{-8}$ and
$C_*:=10^9$. For a power-of-two threshold $d\in[C_*/y_j,1]$, a
\emph{test} consists of nonnegative private prices $\alpha_a$ (integer
multiples of $d$) and dyadic machine prices $\beta_i$ summing to at most
$1$; it \emph{captures} row $c$ if $d_c\ge d$. For every test and every
tested block $B$ disjoint from $Z_j$, we require
\begin{equation}\label{eq:criterion}
 \lambda\bigl\{c:\,a(c)\in B,\;|F_j(c)|<k,\;d_c\ge d\bigr\}
 \le f_j(d):=\frac{2^{-\lceil\delta y_j d\rceil}}{d}.
\end{equation}
For a single fixed test at threshold $d$ on a tested block disjoint from
$Z_j$, the number $X$ of captured short-list jobs is Poisson with mean
$\mu\le f_j(d)$. At threshold $d$, $1/d$ jobs (an integer) certify unit
load, and since $\delta y_j d\ge\delta C_*=10$,
\[
 \Pr(X\ge1/d)
 \le(\ee\mu d)^{1/d}
 \le(\ee\,2^{-\lceil\delta y_j d\rceil})^{1/d}
 \le\exp(-\Omega(\delta y_j)).
\]
We now upgrade this fixed-test bound to dual prices chosen after
observing a random batch of short-list jobs, establishing~\eqref{eq:pressure}.

\begin{lemma}\label{lem:batch}
If~\eqref{eq:criterion} holds at level $j$ for every tested block
disjoint from $Z_j$, then~\eqref{eq:pressure} holds for every fixed set
of $t$ anchors covered by $b$ such blocks.
\end{lemma}

By LP duality, the fractional full-menu optimum of realized counts $N_c$
equals $\max_{\alpha,\beta}\sum_c N_c d_c$ over nonnegative real prices
summing to at most $1$. For fixed dyadic private prices $\alpha_a$, the
next deterministic marking claim reconstructs dyadic machine prices
preserving half of every high score from at most $4/u$ marked jobs,
avoiding a union bound over all $m$-dimensional machine-price vectors.

\begin{claim}\label{clm:marking}
Fix dyadic private prices $\alpha_a$, a cutoff $u>0$, a feasible dyadic
target vector $\beta^*$ ($\sum_a\alpha_a+\sum_i\beta_i^*\le1$), and a
finite multiset of jobs whose target scores $d_c^*$ under
$(\alpha,\beta^*)$ are all at least $u$. There is a sub-multiset of at
most $4/u$ marked jobs, each tagged with a power-of-two threshold
$w\ge u/2$ satisfying $w\le d_c^*<2w$ and $\sum w\le2$, from which we
can reconstruct a feasible dyadic vector $\beta\le\beta^*$ (using only
the unordered multiset of marked types and tags) such that every job in
the multiset has score at least $d_c^*/2$ under $(\alpha,\beta)$.
\end{claim}
\begin{proof}
Start with $\beta=0$ and scan the jobs in any fixed order. For each job
of type $c$, let $w$ be the largest power of two at most $d_c^*$ (so
$u/2<w\le d_c^*<2w$). If its score under $(\alpha,\beta)$ is currently
below $w$, mark the job with tag $w$ and, for every $i\in F_j(c)$, raise
$\beta_i$ if needed to the smallest power of two at least $w/c_i$. Since
$c_i\beta_i^*\ge d_c^*\ge w$ and $\beta_i^*$ is dyadic,
$\beta\le\beta^*$ holds throughout; after scanning the job its score is
at least $w>d_c^*/2$, and scores only increase thereafter.

Whenever a job is marked, its score was below $w$ while
$b_c\alpha_{a(c)}\ge d_c^*\ge w$, so some $i\in F_j(c)$ had
$c_i\beta_i<w$ and is raised to a power of two at least $w/c_i\ge w$.
Because positive dyadic prices at least double when raised,
$\sum_i\beta_i$ increases by at least $w/2$. Feasibility
($\sum_i\beta_i\le1$) forces $\sum w\le2$, so at most $4/u$ jobs are
marked. Finally, each $\beta_i$ is simply the maximum of $0$ and the
prices requested by marked jobs listing $i$, depending only on the
unordered multiset of marked types and tags.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:batch}]
Assume~\eqref{eq:criterion} holds at level $j$, write $y=y_j$, and fix
$t$ anchors covered by $b$ tested blocks as in Lemma~\ref{lem:lists}.
All sums over types below range over their short rows at level $j$. Let
$N_c\sim\Poi(\lambda_c)$ be independent counts and set
\[
 \theta=\frac{\delta y}{64C_*\log(2b)}.
\]

We first bound the exponential moment of the total score for any fixed
dyadic price vector of sum at most $1$. By the explicit anchor bound of
Appendix~\ref{sec:private},
\[
 \sum_c\lambda_c d_c
 \le\sum_a\alpha_a\sum_{c:\,a(c)=a}\lambda_c b_c\le1000.
\]
Terms with $\theta d_c\le1$ contribute at most $2000\theta$ to
$\sum_c\lambda_c(\ee^{\theta d_c}-1)$. Partition the remaining terms
into dyadic bands $w\le d_c<2w$, where $w>1/(2\theta)\ge C_*/y$. At
threshold $w$, zeroing out private prices below $w$ loses no row in the
band (since $b_c\le1$) and leaves every remaining private price a
multiple of $w$. Applying~\eqref{eq:criterion} on each covering block
bounds the band's rate by $bf_j(w)$, so its contribution is at most
\[
 bf_j(w)\ee^{2\theta w}
 \le\frac{b}{w}\ee^{-\delta yw/4}\le\frac{1}{w},
\]
using $2\theta\le\delta y/4$ and $\delta yw/4\ge8C_*\log(2b)$. Summing
$1/w$ over $w>1/(2\theta)$ adds at most $4\theta$, yielding
\begin{equation}\label{eq:fixed-price}
 \sum_c\lambda_c(\ee^{\theta d_c}-1)\le2004\theta.
\end{equation}

Fix the dyadic private prices $\alpha$. We use~\eqref{eq:fixed-price} to
bound the probability that some feasible vector of dyadic machine prices
gives a large total score. For any target vector $\beta^*$ within the
remaining budget, scores below $1/\theta$ contribute at most
\[
 V=\sum_c N_c\min\{b_c\alpha_{a(c)},1/\theta\},\qquad
 \E[\ee^{\theta V}]\le\ee^{2000\theta}.
\]
Only types with $b_c\alpha_{a(c)}\ge1/\theta$ can attain score
$1/\theta$ or higher, and their total rate is at most $1000\theta$ by
Appendix~\ref{sec:private}. Apply Claim~\ref{clm:marking} with cutoff
$u=1/\theta$ to the jobs of target score at least $1/\theta$: since
$\sum w\le2$ and each marked target score is at most $2w$, the marked
jobs contribute at most $4$, while the reconstructed machine prices
$\beta$ (determined solely by the unordered multiset of marked types and
tags) preserve at least half the score of every unmarked high-score job.
Letting $W$ be the total score of the unmarked jobs under
$(\alpha,\beta)$, the total target score is at most $V+4+2W$.

To avoid conditioning on the marks chosen by the scan, we sum over all
candidate marks on these types with feasible reconstructed prices,
dyadic tags $w\ge1/(2\theta)$, and $\sum w\le2$. For a fixed ordered
list $(c^{(r)},w_r)_{r=1}^n$ of types and tags, sum over choices of
distinct occurrences of the indicated types. Applying the Poisson
counting identity of Appendix~\ref{sec:split} type by type gives a
factor $\prod_{r=1}^n\lambda_{c^{(r)}}$ and leaves a fresh Poisson
sample of unmarked jobs; since the list fixes the reconstructed prices,
\eqref{eq:fixed-price} bounds the probability of $W>x$ in this sample by
$\exp((2004-x)\theta)$. Each unordered choice of tagged occurrences
appears exactly $n!$ times, even when some types and tags coincide,
since the occurrences are distinct. Dividing by $n!$ and weighting each
choice by $\ee^{2\theta-\theta\sum w}\ge1$ bounds the total intensity by
\[
 \ee^{2\theta}\sum_{n\ge0}\frac{1}{n!}
 \left(1000\theta
 \sum_{\substack{w\text{ a power of two}\\ w\ge1/(2\theta)}}
          \ee^{-\theta w}\right)^n
 \le \ee^{3000\theta},
\]
where the inner sum is at most $\sum_{r\ge0}\exp(-2^r/2)<2$. Since we
sum over all candidate marks, the bound holds simultaneously for every
target $\beta^*$ chosen after observing the sample. Setting
$x=D_0/64$, we have $\Pr(V>x)\le\exp((2000-x)\theta)$ and the
probability that any mark choice has $W>x$ is at most
$\exp((5004-x)\theta)$; both bounds are at most $\exp(-D_0\theta/128)$.
Outside these events, every target $\beta^*$ with the fixed private
prices yields total score at most $3x+4\le D_0/16$.

Finally, we pass from dyadic prices to the real optimal dual prices and
round to an integral schedule. Take an optimal dual vector for the
fractional optimum above and set prices outside the batch's menus to
$0$. Round each positive price up to a power of two, raise each of the
$t$ private prices to at least $h_0=2^{-\lceil\log_2 t\rceil}$, and
divide all prices by $4$. The first step at most doubles the total price
and the second adds at most $th_0\le1$, so the resulting dyadic vector
is feasible and retains at least a quarter of every score. Each private
price is now a multiple of $h_0/4$, and since $4/h_0\le8t$, weak
compositions give at most $\binom{9t}{t}\le2^{9t}$ possible private
vectors. If every such vector yields total score at most $D_0/16$ for
all feasible dyadic machine prices, the fractional optimum is at most
$D_0/4$, and Lemma~\ref{lem:rounding} then yields an integral optimum of
at most $D_0/2+1\le D_0$. A union bound over the private vectors gives
\[
 \Pr\{\OPT_{\mathrm{short}}>D_0\}
 \le 2^{9t+1}\exp(-D_0\theta/128)
 \le \exp\!\left(10t-\frac{10^5 y}{\log(2b)}\right),
\]
using $t\ge1$ and $D_0\delta/(8192C_*)\ge10^5$.
\end{proof}

\subsection{List-Construction Algorithm, Universal Tests, and Convergence}\label{sec:sweeps}

Start with $F_j(c)=\emptyset$ and $Z_j=\emptyset$ for every anchored
type $c$ and level $j$. All levels share one search graph and one
queue, initially containing all singleton anchor sets. Whenever
purchases create a new heavy pair or lower a forward cost, enqueue
each newly qualifying tested block once. Abort if a block exceeds
$\log^2 m$ anchors (Appendix~\ref{app:time}). When a block $B$ is
dequeued, process it at every level $j$ with $B\cap Z_j=\emptyset$.

Two monotonicity properties explain why the queue works. First,
incidence rates only increase, so edges persist, their costs can
only decrease, and an existing tested block remains a tested block.
Second, for fixed prices the score of a row can only decrease as
its list grows. A short row may also become long, removing it from
the test entirely. Thus a block that has passed all the tests at
level $j$ never needs to be processed again at that level. A block
meeting $Z_j$ remains exempt as well.

At each level $j$, we maintain persistent multiplicative \emph{purchase
prices} $\pi_0,\pi_1,\ldots,\pi_m$ (initialized to $1$, where $\pi_i$
prices offered work on machine $i\ge1$ and $\pi_0$ prices new
exceptions), a persistent \emph{purchase balance} for each short row
$c$, and a persistent \emph{exception balance} for each anchor (all
balances starting at $0$). We process a dequeued block $B$ at level $j$
in $2k+1$ \emph{sweeps}, stopping early if $B$ meets $Z_j$. Each sweep
starts with all currently short rows of $B$. When a row buys an
option, it leaves the remainder of the sweep. Thus surviving rows
retain their lists, but we cannot predict which rows will survive
until a later test. At the start of the sweep we build a single
family of $\exp(O(y_J))$ tests that works for \emph{every subset}
of the starting rows. If any test at threshold $d$ captures rate at
least $f_j(d)/2$ in that subset, some stored test at the same threshold
captures at least $f_j(d)/4$ there (Lemma~\ref{lem:universal}).

Visit each stored test once. Let $E$ be the surviving short rows
it captures. Skip it if $\lambda(E)<f_j(d)/4$. Otherwise freeze
$\pi_0,\ldots,\pi_m$ for this test and run the following continuous
water-filling procedure on a set $E_{\mathrm{act}}$ initially equal
to $E$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Raise the purchase balance of every row $c\in E_{\mathrm{act}}$ at
unit rate, and raise the exception balance of every anchor in $B$ at
rate $\lambda(E_{\mathrm{act}})$.
\item Whenever a row $c\in E_{\mathrm{act}}$ reaches its cheapest
omitted priced cost $\min_{i\notin F_j(c)}\pi_i c_i$ (infinite if none
exists), append a minimizing machine to $F_j(c)$, reset its purchase
balance to $0$, and remove $c$ from $E_{\mathrm{act}}$ and from the
sweep.
\item Stop as soon as $\lambda(E_{\mathrm{act}})<f_j(d)/4$ or some
anchor's exception balance reaches $\pi_0$ (processing simultaneous
events together and adding every anchor at $\pi_0$ to $Z_j$).
\end{enumerate}
At the end of the test, let $\Delta_i$ be the total $\lambda_c c_i$
purchased on machine $i$ ($1\le i\le m$) and $\Delta_0$ the count of
newly exceptional anchors. Add each $\Delta_i$ to its cumulative total
at level $j$ and abort if any total exceeds
$2^{\lceil y_j/2\rceil+1}\lceil\log_2(2m+2)\rceil$ (the \emph{purchase
guard}). Otherwise update all coordinates with $\Delta_i>0$ by
\begin{equation}\label{eq:list-mw}
 \pi_i\gets\pi_i\!\left(1+\frac{\Delta_i}{2^{\lceil y_j/2\rceil}}\right)
 \qquad (0\le i\le m),
\end{equation}
and only then publish newly heavy pairs and forward-cost drops to the
search graph (so the graph respects the purchase guard even on aborted
runs; Appendix~\ref{app:time}).

Why increase the exception balance of \emph{every} anchor in $B$?
During time $dt$ the row balances increase by a total of
$\lambda(E_{\mathrm{act}})\,dt$ after weighting each row by its rate.
Any one anchor in the block gets this same increase in its exception
balance. The proof can therefore choose which anchor to charge
\emph{after} the construction, using information about the offline
schedule that is unavailable to the algorithm.

Equivalently, let $g_c$ be the additional balance needed by row $c$
to buy its cheapest omitted option when a test starts. After time
$z$ in the test, up to and including the stopping time, the increase
in each anchor's exception balance is
\[
 H(z)=\sum_{c\in E}\lambda_c\min\{z,g_c\}.
\]
Here $E$ is the initial captured set. Between successive distinct
gaps $g_c$, the slope is the rate of the rows still active.
Thus we can sort the gaps once and scan them in order, holding the
purchase prices fixed until all events at the stopping time have
been processed.

It remains to construct the family of tests. Recall how
Claim~\ref{clm:marking} raises prices just enough to capture a
selected row. Here we use the same operation at a fixed threshold
$d$. We branch over rows of the distribution table and merge
identical price vectors along the way. The following lemma shows how aggressively we can prune these
branches while retaining a useful test for every possible set of
survivors.

\begin{lemma}[Universal test family]\label{lem:universal}
For fixed lists at level $j$ on a block $B$ of $O(y_J/\log\log m)$
anchors, one can construct $\exp(O(y_J))$ tests in time $\exp(O(y_J))$
times the sparse input size of the block (up to polylogarithmic factors)
such that, for every subset $U$ of short rows and every
$\gamma\in[1/2,1]$, if some test at threshold $d$ captures rate at least
$\gamma f_j(d)$ in $U$, then some stored test at the same threshold
captures rate at least $\gamma f_j(d)/2$ in $U$.
\end{lemma}
\begin{proof}
Write $y=y_j$. For each dyadic threshold $d$ in~\eqref{eq:criterion},
enumerate all private vectors of multiples of $d$ summing to at most $1$
(at most $2^{|B|+1/d}$ choices). For each vector, let $E$ be the set of
short rows with $b_c\alpha_{a(c)}\ge d$; skip the vector if $E$ is
empty. By Appendix~\ref{sec:private}, $\lambda(E)\le1000/d$.

Initialize mass $1$ on $\beta=0$ and set
\[
 n=2/d+1,\qquad q_0=2^{-\lceil\delta yd\rceil}/4096,\qquad
 \varepsilon=\frac{q_0^n}{4(n+1)2^{1/d}}.
\]
For $n$ steps, from each current vector send a fraction
$\lambda_c/\lambda(E)$ of its mass along each $c\in E$, raising
$\beta_i$ for every $i\in F_j(c)$ to the maximum of its old value and
the smallest power of two at least $d/c_i$. Discard over-budget
successors, merge identical vectors, and prune vectors of mass below
$\varepsilon$. Store the initial test $\beta=0$ and every test surviving
a step.

Suppose a target test with machine prices $\beta^*$ captures rate at
least $\gamma f_j(d)$ in $U$, while every stored test at threshold $d$
captures less than $\gamma f_j(d)/2$. Follow the enumeration for the
target's private prices. At each surviving $\beta\le\beta^*$, the target
rows in $U$ still uncaptured have rate at least $\gamma f_j(d)/2$, so
the fraction of mass sent along these rows is at least
\[
 \frac{\gamma f_j(d)}{2\lambda(E)}
 \ge \frac{2^{-\lceil\delta yd\rceil}}{4000}\ge q_0 .
\]
Each such transition stays coordinatewise below $\beta^*$ because the
target captures the row, and raises some machine price to at least $d$;
since positive prices are powers of two, the total machine price
increases by at least $d/2$.

To account for merging and pruning, let $M_h$ be the surviving mass
of paths whose first $h$ transitions have each chosen a still
uncaptured target row in $U$. We track just this portion of a
state's mass even if other paths reach the same state. All such
paths stay below $\beta^*$. Every positive coordinate of a generated
vector is a multiple of $d$, so the number of states below $\beta^*$
at a given step is at most
\[
  \prod_i(1+\lfloor\beta_i^*/d\rfloor)\le 2^{1/d},
\]
using $1+r\le2^r$ for nonnegative integers $r$ and
$\sum_i\beta_i^*\le1$. Pruning can therefore remove at most
$2^{1/d}\varepsilon$ of the tracked mass at a step. It follows that
\[
 M_0=1,\qquad M_{h+1}\ge q_0M_h-2^{1/d}\varepsilon,\qquad
 M_n\ge q_0^n-n2^{1/d}\varepsilon>0 .
\]
This is impossible, since every such path would have raised the total
machine price by at least $nd/2>1$.
Since $n=O(1/d)$ and $1/d\le y/C_*$, we have $1/\varepsilon=\exp(O(y))$,
bounding the number of retained states per step (each with at most $1/d$
positive entries). Computing and merging successors in a dictionary
takes $\exp(O(y_J))$ times a scan of the block across all thresholds,
steps, and private vectors.
\end{proof}

We now show that $2k+1$ sweeps eliminate every violation
of~\eqref{eq:criterion}.

\begin{claim}\label{clm:convergence}
If block $B$ completes all $2k+1$ sweeps at level $j$ without meeting
$Z_j$ or aborting, then $B$ satisfies~\eqref{eq:criterion} at level $j$.
\end{claim}
\begin{proof}
At the end of any sweep, surviving rows have unchanged lists. If some
test at threshold $d$ captured rate at least $f_j(d)/2$ among them,
Lemma~\ref{lem:universal} would yield a stored test capturing rate at
least $f_j(d)/4$ among them; all of those rows were still active when
that stored test halted, contradicting stopping rule~(iii).

Now fix any test at threshold $d$ and let $R$ be the short rows in $B$
captured after the final sweep. Since lists only grow, every row in $R$
was short and captured at the start of every sweep. If
$\lambda(R)\ge f_j(d)$, then in each of the $2k+1$ sweeps, rows of $R$
of total rate strictly exceeding $\lambda(R)-f_j(d)/2\ge\lambda(R)/2$
bought an option and exited. Summing over all $2k+1$ sweeps gives
rate-weighted purchases exceeding $(2k+1)\lambda(R)/2>k\lambda(R)$,
contradicting that each row in $R$ buys at most $k$ options while short.
Thus $\lambda(R)<f_j(d)$.
\end{proof}

\subsection{Hitting Bad Blocks and Proof of Lemma~\ref{lem:lists}}\label{app:bad}

Recall the reference optimal assignment $x_{ci}$ from~\eqref{eq:mean}.
For the analysis only, call a row $c$ \emph{good} in a test if
$\sum_{i\notin F_j(c)} x_{ci}\ge\ee^{-y_j/50}$ and \emph{bad} otherwise.
A good row has enough mass on omitted machines to pay for its cheapest
omitted option. A bad row usually runs on the machines already in its
list. If a test captures many such rows, a large enough sample of them
will force the optimum either to be large or to use an omitted option.
We apply this observation to disjoint blocks in the same Poisson
sample. The set of anchors in the next claim is used only for charging
the exception balances. The algorithm never computes it.

\begin{claim}\label{clm:bad}
Assume~\eqref{eq:pois-opt}, and fix any deterministic prefix of the
construction at level $j$. There exists a set of
$O((\log^2 m)\ee^{y_j/500})$ anchors meeting every block for which some
test in the prefix captures bad rows of total rate at least $f_j(d)/16$
among the rows remaining at the start of that test.
\end{claim}
\begin{proof}
Write $y=y_j$ and $\eta=\ee^{-y/50}$. Take a maximal disjoint family of
$r$ such blocks and select one qualifying test in each. For each chosen
test, let $E$ be its bad rows captured at threshold $d$ among the rows
still present when the test began, so
$f_j(d)/16\le\lambda(E)\le1000/d$. In a single common Poisson sample,
the probability of observing exactly $n=\lceil1000/d\rceil$ jobs from
$E$ is at least
\[
 \ee^{-1000/d}\left(\frac{\ee^{-\delta yd}}{32dn}\right)^n
 \ge \ee^{-y/500},
\]
where $1/d\le y/C_*$ and $dn\le1001$ bound the negative logarithm of the
left-hand side by
$[1000+1001\log(32\cdot1001)]/d+1001\delta y<y/500$. If all $n$ jobs ran
on listed machines, their priced work would be at least $nd\ge1000$;
whenever the optimum is at most $500$, the reference schedule must
therefore send at least one of these jobs to an omitted machine.

Disjoint blocks involve disjoint sets of types, so their count events
are independent, even when the lists share machines. If
$r\ee^{-y/500}$ exceeds a sufficiently large constant, a Chernoff
bound gives at least $r\ee^{-y/500}/2$ such events with probability
at least $0.9$. By~\eqref{eq:pois-opt} and Markov's inequality, the
optimum is at most $500$ with probability at least $0.96$. The two
events thus occur together with probability at least $0.86$, without
requiring independence from the optimum. As the blocks are disjoint,
the jobs forced outside their lists are distinct. Their expected
number is at least $0.4r\ee^{-y/500}$.

For a bad row $c$, the expected number of jobs the reference schedule
sends outside its list $F_j(c)$ (at the chosen test) is
$\lambda_c\sum_{i\notin F_j(c)}x_{ci}<\eta\lambda_c$. Because the blocks
are disjoint, each row occurs in at most one chosen test; summing over
the tests and using $\lambda(E)\le1000/d$ and $1/d\le y/C_*$ gives at
most $1000r\eta y/C_*$, contradicting the lower bound for large $y$
since $\eta=\ee^{-y/50}$. Thus $r=O(\ee^{y/500})$, and by maximality the
union of these $r$ blocks (each of size at most $\log^2 m$) hits every
block in the claim.
\end{proof}

We now complete the offered-work potential argument and prove
Lemma~\ref{lem:lists}.

\begin{proof}[Proof of Lemma~\ref{lem:lists}]
Because every edge in the search graph has cost at least $\log\log m$,
every outward tree of cost at most $256y_J$ has at most
$256y_J/\log\log m$ edges, so every tested block contains at most
$256y_J/\log\log m+1=O(y_J/\log\log m)<\log^2 m$ anchors (ruling out
block-size aborts immediately). Moreover, because there are
$O(m\log m)$ anchors and each tested block is enqueued at most once, the
construction terminates in finitely many steps (Appendix~\ref{app:time}
bounds the block count per anchor by $\exp(O(y_J))$ and analyzes the
preprocessing running time).

Assume~\eqref{eq:pois-opt}. Fix a level $j$, write $y=y_j$,
$U_*=2^{\lceil y/2\rceil}$, and $\eta=\ee^{-y/50}$, and fix a prefix of
tests at level $j$. Let $H_{\mathrm{hit}}$ be the hitting set of
Claim~\ref{clm:bad}, and write $\pi_i^*$ for the prices at the end of
the prefix (including the proposed updates if the last test would
trigger the purchase guard for the first time). Denoting by $E_t$ the
active subset $E_{\mathrm{act}}$ at water-filling time $t$ within each
test, we bound the rate-weighted test clock
$I=\sum_{\mathrm{tests}}\int\lambda(E_t)\,dt$ by charging each increment
$\lambda(E_t)\,dt$ either to good rows or to an anchor in
$H_{\mathrm{hit}}$. (Recall that a row's good/bad classification stays
fixed while it participates in a test, since it exits $E_t$ upon any
purchase.)

If good rows account for at least half of $\lambda(E_t)$, twice their
rate-weighted purchase-balance increase covers the increment. Between
purchases, a row's omitted options stay fixed, so its purchase balance
grows by at most the cost of its cheapest omitted option at the final
prices $\pi^*$; for a good row this cost is at most
$\eta^{-1}\sum_{i:\,c_i<\infty}\pi_i^* c_i x_{ci}$. Each row
participates in at most $k$ such periods, including any unfinished one,
since it stops participating once its list reaches length $k$.

Otherwise, the bad rows in $E_t$ have total rate at least
$\lambda(E_t)/2\ge f_j(d)/8$. These rows were already present and bad at
the start of the test, so $H_{\mathrm{hit}}$ contains an anchor of the
current block. We charge the increment to that anchor, whose exception
balance grows at rate $\lambda(E_t)$ and never exceeds
$\pi_0\le\pi_0^*$ (once it reaches $\pi_0$, the anchor enters $Z_j$ and
receives no further charges at this level).

Summing both charges over all tests and applying~\eqref{eq:mean} yields
\begin{equation}\label{eq:I-bound}
 I\le 40k\eta^{-1}\sum_{i=1}^m\pi_i^*+|H_{\mathrm{hit}}|\pi_0^* .
\end{equation}
Weighting each row's spending by $\lambda_c$, total spending on machines
is at most $I$; since each processed block contains at most $\log^2 m$
anchors, total spending on exceptions is at most $(\log^2 m)I$. Because
$\pi_i$ is frozen within each test, the final potential
$\Phi^*=\sum_{i=0}^m\pi_i^*$ satisfies
\[
 \Phi^*-(m+1)
 =U_*^{-1}\sum_{\mathrm{tests}}\sum_{i=0}^m\pi_i\Delta_i
 \le(1+\log^2 m)I/U_* \le \Phi^*/2,
\]
where the last inequality follows from~\eqref{eq:I-bound},
$|H_{\mathrm{hit}}|=O((\log^2 m)\ee^{y/500})$, $k=\lceil\log^6 m\rceil$,
$\eta=\ee^{-y/50}$, $U_*=2^{\lceil y/2\rceil}$, and
$y\ge10^6\log\log m$. Thus $\Phi^*\le2m+2$.

In any single test on a block $B$, each row buys at most once. Since
$c_i\le1$ for every purchase, Appendix~\ref{sec:private} gives
$\Delta_i\le1000(\log m)|B|\le1000\log^3 m$ for $i\ge1$ and
$\Delta_0\le|B|\le\log^2 m$, so $\Delta_i\le U_*$ for all
$0\le i\le m$. Applying $\log(1+x)\ge x/2$ for $0\le x\le1$
to~\eqref{eq:list-mw} gives, for every $0\le i\le m$,
\[
 \frac{1}{2U_*}\sum_{\mathrm{tests}}\Delta_i
 \le\log\pi_i^*\le\log\Phi^*\le\log(2m+2).
\]
Because $\log(2m+2)<\lceil\log_2(2m+2)\rceil$, the purchase guard cannot
fail even on the last proposed update; moreover, since
$U_*=2^{\lceil y/2\rceil}\le2\ee^{y/2}$ and
$4\log(2m+2)\le5\log m<\ee^{y/2}$ (as $y\ge10^6\log\log m$), we have
$2U_*\log(2m+2)<\ee^y$, establishing both bounds in~\eqref{eq:traffic}
and ruling out both purchase-guard and block-size aborts.
Every block of the final graph was enqueued when it first qualified.
If it is disjoint from the final $Z_j$, it completed all its sweeps
at level $j$. Claim~\ref{clm:convergence} gave~\eqref{eq:criterion}
at that time, and the monotonicity of captured short-row rates
preserves it to the end. Lemma~\ref{lem:batch} now
gives~\eqref{eq:pressure}.
\end{proof}

\section{Scaling, Poisson Coupling, and Implementation}\label{app:scale}

\subsection{Tail Removal and Poisson Coupling}\label{sec:benchmark}

We first verify the tail-removal and rounding bounds of
Section~\ref{sec:restart}. Adopting the notation there, by the choice of
$b_{\mathrm{tail}}$ the probability that any of the remaining $T-1$ jobs
exceeds $b_{\mathrm{tail}}$ is at most $1/2$. Counting realizations in
which exactly one job exceeds $b_{\mathrm{tail}}$ gives
\begin{align*}
 \E[\OPT_T]
 \ge \E[p_{\max}]
 &\ge T\E[p_{\min}\ind_{\{p_{\min}>b_{\mathrm{tail}}\}}]
      \Pr(p_{\min}\le b_{\mathrm{tail}})^{T-1} \\
 &\ge \frac{T}{2}\E[p_{\min}\ind_{\{p_{\min}>b_{\mathrm{tail}}\}}],
\end{align*}
which settles $b_{\mathrm{tail}}=0$. For $b_{\mathrm{tail}}>0$,
minimality of $b_{\mathrm{tail}}$ implies
$\Pr(p_{\min}>b_{\mathrm{tail}}/2)>1/(2T)$, whence
$\Pr(p_{\max}>b_{\mathrm{tail}}/2)\ge1-\ee^{-1/2}$ and
$b_{\mathrm{tail}}\le2\E[\OPT_T]/(1-\ee^{-1/2})$.

Running every remaining job on a fastest machine yields makespan at most
$Tb_{\mathrm{tail}}$, so deleting entries above $Tb_{\mathrm{tail}}$
does not change the optimum of the remaining jobs. On every retained
entry, $\Delta\tilde{p}_{ti}\le2p_{ti}+\Delta$; summing along an optimal
assignment gives
$\Delta\OPT_T(\tilde{p})\le2\OPT_T+T\Delta=2\OPT_T+b_{\mathrm{tail}}$.
Taking expectations and using $\Delta\le b_{\mathrm{tail}}=O(\E[\OPT_T])$
establishes~\eqref{eq:round-scale}.

We now couple the rounded fixed-horizon model to the Poissonized sample
to prove Lemma~\ref{lem:goodscale}.

\begin{proof}[Proof of Lemma~\ref{lem:goodscale}]
For at most $T$ independent slots at scale $g\ge16Q$, Markov's
inequality bounds the probability that the rounded optimum exceeds $g$
by $1/16$. On the complementary event, the optimal assignment uses only
entries at most $g$ and has normalized load at most $1$. To bound the
expectation, cut the block immediately after the first job pushing its
normalized optimum above $1$ and repeat on the suffix. Each piece fits
at load $2$ by placing any crossing job on its fastest retained machine,
and each cut leaves a fresh suffix, so the conditional probability of
another cut is at most $1/16$. Concatenating the pieces gives expected
optimum at most $2/(1-1/16)=32/15$.

Take the first $T'$ slots of an infinite i.i.d.\ sequence, with
$T'\sim\Poi(2T)$ independent of the sequence. Conditional on $T'$, apply
the bound to each of $\lceil T'/T\rceil$ consecutive blocks of length at
most $T$. Since $\E[\lceil T'/T\rceil]\le1+\E[T']/T=3$, we obtain
$\E[\OPT_{\Poi}]\le3\cdot32/15<20$.

For the second assertion, let $F_t$ denote failure by slot $t$ in the
same infinite sequence. Failure persists on every extension, so for
$t\le T$, $\Pr(F_t)\Pr(T'\ge T)\le\Pr(F_{T'})$. Since
$\Pr(T'\ge T)\ge1/2$, Proposition~\ref{prop:attempt} gives
$\Pr(F_t)=o(1)\le1/8$ for sufficiently large $m$.
\end{proof}

\subsection{Running-Time Analysis}\label{app:time}

Let $S$ denote the sparse size of the distribution table ($m$ plus the
number of rows and finite entries in the table), let $N$ denote the
total sparse input size ($S$ plus $T$ and the total number of finite
entries across the $T$ arriving jobs), and let $\tO(\cdot)$ suppress
factors polylogarithmic in $N$.

\begin{proposition}\label{prop:runtime}
On every sequence of jobs with at least one eligible machine each,
the algorithm of Theorem~\ref{thm:main} runs in $N^{1+o(1)}$ total
time, including preprocessing and restarts. The bound is $O(N)$
when we use only the fastest-machine policy and
$\tO(N+S\exp(O(y_J)))$ otherwise.
\end{proposition}

\begin{proof}
When $m<16$, or when $m\ge16$ and either $J=0$ or $y_J>\log m$,
Section~\ref{sec:together} uses only the fastest-machine policy.
One scan of each arriving row suffices. In the remaining cases we
simulate both policies. Jobs outside the support go directly to a
fastest machine without changing the internal state. We give the
bounds for sufficiently large $m$, when
$y_J=\Theta(\log m/(\log\log m)^{1/4})$. For bounded $m$ in this
branch, all factors depending only on $m$ are constant.

To identify arriving rows online, sort each sparse vector by machine
index and store the distribution table in a trie with balanced
dictionaries at its nodes, taking $\tO(S)$ preprocessing time and one
pass over each sorted arrival up to logarithmic factors. Within each
fixed-scale attempt, Appendix~\ref{sec:private-proof} computes the
fractional assignment and deterministic rounding (Lemma~\ref{lem:private})
in $\tO(S)$ time, even on an abort when~\eqref{eq:pois-opt} fails.

Next, we bound the backup-list construction (Lemma~\ref{lem:lists}) and
incremental block enumeration at a fixed scale. Checking the cumulative
purchase guard before publishing new links bounds the preprocessing
search even on attempts for which~\eqref{eq:pois-opt} fails. Indeed, for
sufficiently large $m$, the rates at every level $j$ satisfy
\begin{align*}
 \sum_i\lambda_{ai}^{(j)} &\le 1000k\log m
   &&\text{for every anchor }a, \\
 \sum_a\lambda_{ai}^{(j)} &\le \tau^{-1}\ee^{y_j}
   &&\text{for every machine }i,
\end{align*}
where the first bound follows from Appendix~\ref{sec:private} and the
list length limit, and the second follows because the purchase guard
bounds the work offered to any machine by
$2^{\lceil y_j/2\rceil+1}\lceil\log_2(2m+2)\rceil\le\ee^{y_j}$ and every
entry counted in $\lambda_{ai}^{(j)}$ costs more than $\tau$.

We publish both directions of a link when the pair first becomes heavy
at a level, and a new forward version whenever the integer forward cost
decreases (there are $O(\log m)$ versions per incidence
by~\eqref{eq:fwd-rate}, and earlier costs remain valid upper bounds).
Because rates only increase, any pair ever published at forward cost $d$
has rate at least $2^{-200(d+1)-100\log_2\log m}$ (including $d=0$), and
a reverse link at level $j$ has rate at least $2^{-y_j}$. Place each
published link of real search cost $R_e\ge\log\log m$ into the integer
cost bucket $b_e:=\lfloor R_e\rfloor\ge1$ (for sufficiently large $m$,
so $R_e<2b_e$). The preceding rate bounds limit each vertex to
$\exp(O(b))$ outgoing links in bucket $b$ across all levels over the
entire construction, with the $\log\log m$ baseline fee absorbing the
choice of level and polynomial factors in $\log m$.

Fix a root anchor. Every outward tree of actual cost $\sum_e R_e\le256y_J$
has integer bucket sum $\sum_e b_e\le\lfloor 256y_J\rfloor$ and at most
$256y_J/\log\log m$ edges. Encode an ordered tree by its parenthesis
sequence, the integer composition $(b_e)$ of its bucket sum, and the
index of the outgoing link used within bucket $b_e$ at each edge. There
are $\exp(O(y_J))$ choices of shape and integer bucket composition, and
at most $\prod_e\exp(O(b_e))=\exp(O(y_J))$ choices of links (even if
vertex labels repeat, identifying equal labels and taking an outward
spanning tree preserves reachability at no greater actual cost).
Choosing any subset of the reached anchors containing the root preserves
the $\exp(O(y_J))$ bound, so every tested block has
$O(y_J/\log\log m)<\log^2 m$ anchors, and because every member must
serve as a root, each input row belongs to at most $\exp(O(y_J))$ tested
blocks.

To detect tested blocks incrementally as links are published, for each
root we enumerate ordered shapes and integer bucket compositions $(b_e)$
with $\sum_e b_e\le\lfloor 256y_J\rfloor$ and embed edges in a fixed
parent-before-child order: a partial embedding waits in a bucket indexed
by its next parent label and required integer cost bucket $b_e$,
extending along all matching already-published links upon entry and
along each newly published matching link thereafter (so each extension
is generated once). Before recording roots, we filter each completed
embedding by its actual real cost $\sum_e R_e\le256y_J$; for each
qualifying embedding and each subset of reached anchors containing the
root, we mark that root in a dictionary keyed by the sorted subset,
enqueuing the subset once all of its members are marked (starting from
singletons). This detects precisely the tested blocks of
Definition~\ref{def:tested-block}. There are at most $\exp(O(y_J))$
partial and complete embeddings per root and $O(m\log m)$ roots, and
each input row participates in at most $\exp(O(y_J))$ processed blocks,
so the sparse input sizes of processed blocks sum to
$\tO(S\exp(O(y_J)))$. When generating a successor along row $c$ in
Lemma~\ref{lem:universal}, discard it immediately if $c_i<d$ for some
$i\in F_j(c)$ (which would require price $d/c_i>1$); otherwise the
required dyadic price lies in $[d,1]$. Sorting the remaining purchase
gaps with a common anchor-balance offset executes each water-filling
test in one scan and sort, and storing nonzero increments
in~\eqref{eq:list-mw} in a dictionary updates prices and checks the
guard in one scan of the block (up to logarithmic factors). Accounting
for levels, sweeps, and the test family of Lemma~\ref{lem:universal}
adds another $\exp(O(y_J))$ factor, giving $\tO(S\exp(O(y_J)))$
preprocessing time per attempt even on aborted attempts.

Having bounded preprocessing at each scale, we turn to online state
maintenance and total work across all scales. We maintain lower
components and level groups by disjoint-set union with union-by-size
(moving the smaller member list into the larger, adding budgets or
balances), so each vertex moves logarithmically often. A balance
closure scans its group once and freezes it; closing an individual copy
sets one flag; each copy becomes ever-shared at most once (when we scan
its machine's $J$ lower copies to link all ever-shared copies and close
levels $j'\le h-2$); retirement scans only the live side, so each lower
vertex retires at most once. The algorithm never maintains pieces or
combined components. We store cycles by run length and update each
virtual makespan in constant time via per-machine load counters. With
arrival row indices available, maintaining $O(m(\log m)(J+1))$ vertices
and scanning lists of length at most $k$ costs $\tO(m+T)$ per attempt.

Finally, the scale grid ends at $G=O(T^2)$, so there are at most
$O(\log(2T))$ scales even on unsuccessful runs. Summing across all
scales yields $\tO(N+S\exp(O(y_J)))$ total time, which is $N^{1+o(1)}$
since $m\le S\le N$ and $y_J=O(\log m/(\log\log m)^{1/4})$.
\end{proof}

\end{document}